\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={The Arlot–Genuer conjecture fails for volume-split forests},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 62G08, 62G20, 68T05, 60D05, 41A25},
  pdfkeywords={random forests, purely random forests, minimax rates, random partitions, bias, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{count_10}{0.085}{%
  \ifstrequal{#1}{count_2}{0.270}{%
  \ifstrequal{#1}{count_3}{0.212}{%
  \ifstrequal{#1}{count_4}{0.174}{%
  \ifstrequal{#1}{forest_10}{0.170}{%
  \ifstrequal{#1}{forest_2}{0.540}{%
  \ifstrequal{#1}{forest_3}{0.423}{%
  \ifstrequal{#1}{forest_4}{0.349}{%
  \ifstrequal{#1}{mean_gap_percent}{24.7}{%
  \ifstrequal{#1}{minimax_10}{0.286}{%
  \ifstrequal{#1}{minimax_2}{0.667}{%
  \ifstrequal{#1}{minimax_3}{0.571}{%
  \ifstrequal{#1}{minimax_4}{0.500}{%
  \ifstrequal{#1}{root_10}{0.103}{%
  \ifstrequal{#1}{root_2}{0.586}{%
  \ifstrequal{#1}{root_3}{0.367}{%
  \ifstrequal{#1}{root_4}{0.268}{%
  \ifstrequal{#1}{scaled_mean_1}{0.08333}{%
  \ifstrequal{#1}{scaled_mean_16}{0.13445}{%
  \ifstrequal{#1}{scaled_mean_4}{0.11982}{%
  \ifstrequal{#1}{scaled_mean_64}{0.14385}{%
  \ifstrequal{#1}{scaled_mean_limit}{0.19101}{%
  \ifstrequal{#1}{scaled_tree_1}{0.0833}{%
  \ifstrequal{#1}{scaled_tree_16}{0.1043}{%
  \ifstrequal{#1}{scaled_tree_4}{0.0999}{%
  \ifstrequal{#1}{scaled_tree_64}{0.1054}{%
  \ifstrequal{#1}{scaled_tree_limit}{0.1057}{%
  \ifstrequal{#1}{tree_10}{0.093}{%
  \ifstrequal{#1}{tree_2}{0.369}{%
  \ifstrequal{#1}{tree_3}{0.268}{%
  \ifstrequal{#1}{tree_4}{0.211}{%
  \ifstrequal{#1}{tree_gap_percent}{0.3}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[The Arlot--Genuer conjecture fails for volume-split...]{The Arlot--Genuer conjecture fails for volume-split forests}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{January 1, 2027}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $1$ of $1$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/volume-split-forests-miss-the-c2-minimax-rate}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
A purely random forest averages $q$ regression trees whose partitions ignore the data. We choose a leaf with probability equal to its volume and cut it uniformly along a random axis, in dimension $d\ge2$. Leaves carry thresholded least squares fits spanned by a finite downward closed set of monomials containing $1$. For uniform design, Gaussian noise and large $n$ we determine up to constants, for every $q$, the smallest worst-case squared error over a smoothness ball, on the cube or a concentric interior cube, among deterministic nonnegative weights, leaf numbers and axis laws. Only one fixed axis law attains it. We find the leading population bias for fixed positive axis laws and Hölder continuous highest derivatives. For leaf averages and $C^2$ functions the error exceeds $n^{-4/(d+4)}$ by a power of $n$ for every $q$, but another estimator attains this rate. So the conjecture of Arlot and Genuer fails for the example they name, volume splits with uniform axes. Their broader conjecture, on other forests of leaf averages, is not addressed. Companion page and archive: \url{https://mathdiscoveries.org/results/volume-split-forests-miss-the-c2-minimax-rate}.
\end{abstract}

\maketitle

\section{Setting and main results}\label{sec:main}

A purely random forest averages regression trees whose partitions do not depend on the data. Arlot and Genuer \cite{arlot2014} study trees that take the mean of the responses in each leaf. They showed in dimension one that, away from the boundary, averaging can square the order of the bias of a single tree. In their Model~3, called PURF, cells are repeatedly chosen with probability equal to their length and cut at a uniform place. They conjecture that some purely random forests reach the minimax rate for $C^2$ functions in dimension $d$ too, and they name an example \cite[Section~8.3]{arlot2014}: ``For instance, this should be the case with the generalization of the PURF model to any $d\ge1$, consisting in replacing `length' by `volume' in Model~3, and by choosing uniformly a coordinate $j$ before performing the split along it.'' We show that this example fails for every $d\ge2$, and we determine how well volume-split forests can do.

The reason is the shape of the leaves. In a partition with $K$ leaves, the leaf of a uniform random point has a volume of order $1/K$ in probability. But the cuts that made it are shared out at random among the axes, so it is often long in some directions and thin in others. If the axes are chosen uniformly, the mean square of each side of this leaf is of order $K^{-g}$, where $g=2-2\sqrt{1-1/d}<2/d$ is the exponent for constant fits in Theorem~\ref{thm:main}(5). The squared side of a cube of volume $1/K$ is $K^{-2/d}$, which is smaller. Consider the infinite forest that averages the exact leaf means of $f$, with $K$ leaves in every tree and uniformly chosen axes. Over the unit ball of $C^2$ its worst squared bias has the order $K^{-2g}$ and not $K^{-4/d}$. For the variance over the data, averaging over the partitions improves the upper bound $CK/n$ for one tree by a power of $\log K$. Other leaf numbers, axis laws and weights can change these orders, but we prove that none of the allowed choices has a worst risk of smaller order than Theorem~\ref{thm:main}(2) states.

\paragraph{Partitions.}
Fix an integer $d\ge2$. Let $E=[0,1]^d$, and let $D$ be $E$ or $[\varepsilon,1-\varepsilon]^d$ with $0<\varepsilon<1/2$. An \emph{axis law} is a probability vector $p=(p_1,\dots,p_d)$. The \emph{volume-split partition} with $K$ leaves and axis law $p$ starts with the single box $E$. At each of $K-1$ steps, given the present partition, one of its boxes is chosen with probability equal to its volume. An axis $i$ is drawn from $p$, and the box is cut perpendicular to axis $i$ at a uniform fraction of its side. The axis and the fraction are independent of each other, of the choice of the box and of all earlier steps.

\paragraph{Trees.}
Let $\Lambda\subset\{0,1,2,\dots\}^d$ be finite and downward closed, with $0\in\Lambda$. The \emph{local model} on a box is the span of the monomials $x^\nu$, $\nu\in\Lambda$. Let $e_i$ be the $i$-th unit multi-index, $r_i\ge1$ the least $k$ with $ke_i\notin\Lambda$, and $R=\max_ir_i$. The data are independent pairs $(X_j,Y_j)$, $1\le j\le n$, with $X_j$ uniform on $E$ and $Y_j=f(X_j)+\xi_j$, where the $\xi_j$ are standard Gaussian and independent of the $X_j$. Let $\phi_0,\phi_1,\dots$ be the orthonormal Legendre polynomials on $[0,1]$ with positive leading coefficients, and $\varphi_\nu(y)=\prod_i\phi_{\nu_i}(y_i)$. A leaf $\mathcal C=\prod_i[a_i,a_i+\ell_i]$ has local coordinates $y_i(x)=(x_i-a_i)/\ell_i$. If $\mathcal C$ holds $m\ge1$ design points and the Gram matrix $G=m^{-1}\sum_{X_j\in\mathcal C}\varphi(y(X_j))\varphi(y(X_j))^T$ of the vector $\varphi=(\varphi_\nu)_{\nu\in\Lambda}$ has smallest eigenvalue at least $1/2$, the leaf is \emph{accepted}, and the tree estimator on $\mathcal C$ is the least squares fit of its data in the local model. Otherwise it is $0$ on $\mathcal C$. For $\Lambda=\{0\}$ it is the mean of the responses in the leaf, and $0$ on empty leaves.

\paragraph{Forests and risk.}
For finite $q$ an \emph{ensemble} of $q$ trees has weights $a_j\ge0$ with sum one, leaf numbers $K_j\ge1$ and axis laws $p_j$, all deterministic. Its forest is $\hat f=\sum_ja_j\hat f_j$, where the trees use the same data, and their partitions are independent of each other and of the data. For $q=\infty$ an ensemble is a probability distribution on pairs $(K,p)$, and $\hat f$ is the mean of the tree estimator, given the data, over the pair and the partition. For $m\ge0$ let $\mathcal F_m$ be the set of real $f\in C^m(E)$ whose partial derivatives of all orders $0,\dots,m$ are bounded by $1$ in absolute value, and $\mathcal F_{m,\eta}$ the set of those whose derivatives of order $m$ also satisfy $|a(x)-a(y)|\le|x-y|^\eta$. With $\|\cdot\|$ and $\|\cdot\|_D$ the norms of $L^2(E)$ and $L^2(D)$, put
\[
  \mathrm{Risk}_n(q)=\inf\ \sup_{f\in\mathcal F_{2R}}\mathbb E\|\hat f-f\|_D^2,
\]
with the infimum over all ensembles of $q$ trees. For the population version, let $P$ be the orthogonal projection of $L^2(E)$ onto the functions that lie in the local model on every leaf, and $F_{K,p}f=\mathbb E[Pf]$.

\paragraph{Exponents.}
Let $\pi_i(t)=t(2+2r_i-t)/(4r_i)$. For an axis law $p$ let $b_i$ be the smaller root of $\pi_i(t)=p_i$, and put $b(p)=\min_ib_i$ and $J(p)=\{i:b_i=b(p)\}$. Let $L=(\log n)^{(d-1)/2}$. We write $A\asymp B$ if $cB\le A\le CB$ with constants $0<c<C$ that depend only on $d$, $\Lambda$ and $D$ (in (4) also on $p$). Terms with $q=\infty$ in the denominator are $0$.

\begin{theorem}[Optimal risk]\label{thm:main}
Let $d$, $\Lambda$ and $D$ be as above.
\begin{enumerate}
\item \emph{(Axis law.)} There is exactly one $g\in(0,1)$ with $\sum_i\pi_i(g)=1$. The axis law $p^*=(\pi_i(g))_i$ has positive entries and $b(p^*)=g$. Every other axis law has $b(p)<g$.
\item \emph{(Risk.)} For all large $n$ and all $q\in\{1,2,\dots\}\cup\{\infty\}$,
\[
  \mathrm{Risk}_n(q)\asymp\min_{1\le K\le n}\Bigl[K^{-2g}+\frac{K^{-g}}q+\frac K{nL}+\frac K{nq}\Bigr].
\]
With $Q=(nL)^{g/(1+2g)}$ this order is
\[
\begin{cases}
  n^{-g/(1+g)}\,q^{-1},&q\le L,\\
  (nL)^{-g/(1+g)}\,q^{-1/(1+g)},&L\le q\le Q,\\
  (nL)^{-2g/(1+2g)},&q\ge Q.
\end{cases}
\]
\item \emph{(Attainment.)} For all large $n$ and all $q$, the order in \textup{(2)} is attained with equal weights, the law $p^*$ and one number $K\le n$ of leaves for all trees. For $q_n\in\{1,2,\dots\}\cup\{\infty\}$, there is $C$ with $\mathrm{Risk}_n(q_n)\le C\,\mathrm{Risk}_n(\infty)$ for all large $n$ if and only if there is $c>0$ with $q_n\ge cQ$ for all large $n$. Here $C$, $c$ and the bounds for $n$ may depend on the sequence. If all trees must use one fixed law $p\ne p^*$, the infimum over these ensembles divided by $\mathrm{Risk}_n(q)$ tends to infinity, uniformly in $q$.
\item \emph{(Bias.)} Let $p$ have positive entries, $b=b(p)$, $J=J(p)$ and $F_K=F_{K,p}$. There are $c_i>0$, $i\in J$, such that for $0<\eta\le1$, with some $\delta,C>0$, for all $K\ge1$ and $f\in\mathcal F_{2R,\eta}$,
\begin{gather}
  \Bigl\|K^b(f-F_Kf)-\sum_{i\in J}c_i(-1)^{r_i}\partial_i^{r_i}\bigl(w_i\partial_i^{r_i}f\bigr)\Bigr\|\le CK^{-\delta},\label{eq:limit}\\
  w_i(x)=[x_i(1-x_i)]^{r_i-b/2}\prod_{l\ne i}[x_l(1-x_l)]^{-b/2},\notag\\
  \Bigl\|f-\frac{2^bF_{2K}f-F_Kf}{2^b-1}\Bigr\|\le CK^{-b-\delta}.\notag
\end{gather}
Moreover $\sup_{f\in\mathcal F_{2R}}\|f-F_Kf\|_D^2\asymp K^{-2b}$ for all $K\ge1$.
\item \emph{(Constant fits.)} Let $\Lambda=\{0\}$. Then $p^*$ is uniform, $g=2-2\sqrt{1-1/d}$ and $dg<2$. There are $c,\tau>0$ with
\[
  \mathrm{Risk}_n(q)\ge c\,n^{-4/(d+4)+\tau}\quad\text{for all large $n$ and all $q$.}
\]
For $p=p^*$ the supremum in \textup{(4)} is of order $K^{-2g}$, larger than $K^{-4/d}$ by a power of $K$. For $d=2$ we have $g=2-\sqrt2$, and for $q\ge Q$ the risk is of order $(n\sqrt{\log n})^{-2g/(1+2g)}$ with $2g/(1+2g)=0.539\ldots<2/3$.
\end{enumerate}
\end{theorem}

The lower bound in Theorem~\ref{thm:main}(2) needs only two regression functions. Let $\Phi_\beta(K)=K^{-2\beta}+K^{-\beta}/q+K/(nL)+K/(nq)$.

\begin{proposition}[Two functions]\label{prop:two}
\textup{(a)}~There are $h\in\mathcal F_{2R}$ and $c>0$ such that for all large $n$, all $q$ and every ensemble, the larger of the risks $\mathbb E\|\hat f-f\|_D^2$ at $f=1$ and $f=h$ is at least $c\min_{K\le n}\Phi_g(K)$. \textup{(b)}~For a fixed $p$ with positive entries there is $c>0$ such that for all large $n$ and all $q$ the worst risk over $\mathcal F_{2R}$ of every ensemble with common law $p$ is at least $c\min_{K\le n}\Phi_{b(p)}(K)$.
\end{proposition}

\begin{proposition}[Constant fits]\label{prop:fits}
Let $\Lambda=\{0\}$. There are $h\in\mathcal F_2$ and $c,\tau>0$ such that for all large $n$, all $q$ and every ensemble, the larger of the risks at $f=1$ and $f=h$ is at least $c\min_{K\le n}\Phi_g(K)$, and $\min_{K\le n}\Phi_g(K)\ge n^{-4/(d+4)+\tau}$.
\end{proposition}

\begin{proposition}[A bound for every sample size]\label{prop:explicit}
Let $\Lambda=\{0\}$. There are $h\in\mathcal F_2$ and $c>0$ such that for all $n\ge1$, all $q$ and every ensemble, the larger of the risks at $f=1$ and $f=h$ is at least $c\,n^{-18/(18+5d)}$. Here $18/(18+5d)<4/(d+4)$.
\end{proposition}

\begin{proposition}[Another estimator]\label{prop:bench}
There is $C$, depending only on $d$, such that for every $n\ge1$ some estimator $\tilde f$ of the same data has $\sup_{f\in\mathcal F_2}\mathbb E\|\tilde f-f\|^2\le Cn^{-4/(d+4)}$.
\end{proposition}

\paragraph{The example of Arlot and Genuer.}
Their generalized model with $k$ splits is the volume-split partition with $K=k+1$ leaves and the uniform axis law. Their trees average the responses over each leaf, and their forests average the trees. So they are ensembles for $\Lambda=\{0\}$. By Propositions~\ref{prop:explicit} and~\ref{prop:bench} the worst risk of every such forest over $\mathcal F_2$ exceeds that of another estimator by a factor of at least a constant times a positive power of $n$. So this forest does not reach the minimax rate for $C^2$ functions for any $d\ge2$, on the cube or inside it, however $K$ and $q$ are chosen for each $n$. The risks at the two fixed functions $1$ and $h$ cannot both be $O(n^{-4/(d+4)})$ either. The sentence before the quoted one conjectures more broadly that some purely random forest model reaches the rate in dimension $d$. In their models a tree is the leaf mean for a random partition that is independent of the data, and for such forests we do not address this. Inside the cube it is known for Mondrian forests, which use another rule \cite[Theorem~3]{mourtada2020}. If other fits are allowed, the answer is yes, as the estimator of Proposition~\ref{prop:bench} is a tree with affine fits on a partition into equal cubes.

\begin{table}[t]\papertablefit{1}
\centering
\caption{Exponents for constant fits and the worst risk over $\mathcal F_2$, without the powers of $\log n$. The risk of the best volume-split tree and of the best forest is $n$ to minus the exponent shown, and that of the estimator of Proposition~\ref{prop:bench} is at most this. The last column is the exponent $g/(1+2g)$ of $n$ in the number $Q$ of trees.}
\label{tab:exp}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rccccc@{}}
\toprule
$d$ & $g$ & one tree & forest & $4/(d+4)$ & trees\\
\midrule
$2$ & \val{root_2} & \val{tree_2} & \val{forest_2} & \val{minimax_2} & \val{count_2}\\
$3$ & \val{root_3} & \val{tree_3} & \val{forest_3} & \val{minimax_3} & \val{count_3}\\
$4$ & \val{root_4} & \val{tree_4} & \val{forest_4} & \val{minimax_4} & \val{count_4}\\
$10$ & \val{root_10} & \val{tree_10} & \val{forest_10} & \val{minimax_10} & \val{count_10}\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]\papertablefit{2}
\centering
\caption{Population errors for $d=2$, constant fits, the uniform axis law and $f(x)=x_1$: $K^g\,\mathbb E\|f-Pf\|^2$ for one tree and $K^{2g}\|f-F_Kf\|^2$ for the infinite forest. The script \texttt{compute.py} finds the two errors exactly, as rational numbers. The table shows numerical values after scaling, and of the limits derived in Section~\ref{sec:proofs}.}
\label{tab:bias}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lccccc@{}}
\toprule
$K$ & $1$ & $4$ & $16$ & $64$ & limit\\
\midrule
one tree & \val{scaled_tree_1} & \val{scaled_tree_4} & \val{scaled_tree_16} & \val{scaled_tree_64} & \val{scaled_tree_limit}\\
forest & \val{scaled_mean_1} & \val{scaled_mean_4} & \val{scaled_mean_16} & \val{scaled_mean_64} & \val{scaled_mean_limit}\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:exp} lists the exponents. Table~\ref{tab:bias} shows how slowly \eqref{eq:limit} can set in. At $K=64$ the value for one tree is about \val{tree_gap_percent} percent below its limit, but that for the forest is still about \val{mean_gap_percent} percent below.

\begin{lemma}[Rescaling]\label{lem:affine}
Let $y'$ be an affine map of $\mathbb R^d$ that maps a leaf $\mathcal C$ onto $E$. For some permutation $\sigma$, each $y'_j$ is $y_{\sigma(j)}$ or $1-y_{\sigma(j)}$. The functions $\varphi_\nu\circ y'$, $\nu\in\Lambda$, span the local model on $\mathcal C$ if and only if $\{\nu\circ\sigma^{-1}:\nu\in\Lambda\}=\Lambda$. In that case $y'$ and $y$ accept the same leaves and give the same fit for all data.
\end{lemma}
\begin{proof}
The affine bijection $y'\circ y^{-1}$ of $E$ maps vertices to vertices and edges to edges. So it permutes the coordinates and reflects some of them. As $\phi_k(1-s)=(-1)^k\phi_k(s)$, we get $\varphi_\nu\circ y'=\pm\varphi_{\nu\circ\sigma^{-1}}\circ y$. All $\varphi_\mu\circ y$ are linearly independent, which gives the criterion. If it holds, $\varphi\circ y'=M(\varphi\circ y)$ with a signed permutation matrix $M$. So the Gram matrices have the same eigenvalues, and on an accepted leaf both fits are the unique least squares fit in the same space.
\end{proof}

\paragraph{What the theorem does not say.}
The design is uniform and the noise Gaussian. Weights, leaf numbers and axis laws are deterministic and the weights are nonnegative, so the theorem does not cover forests tuned on the data or rules that choose the axis by the shape of the cell. The extrapolation in (4) has a negative weight and concerns the population bias only. The constants and the thresholds for $n$ are not computed. The limit \eqref{eq:limit} needs an axis law with positive entries.

\paragraph{Prior work.}
For $d=1$ and constant fits Arlot and Genuer bound the squared bias of the infinite forest and of one tree in this model \cite[Corollaries~7 and~8]{arlot2014}. They observe that in their models the first is of the order of the square of the second. In dimension one this is a statement about points away from the boundary. For $f(x)=x$ and $k$ splits the integrals over $[0,1]$ are of order $k^{-3}$ and $k^{-2}$. For $d\ge2$ and the worst case over $\mathcal F_{2R}$ the relation holds on the whole cube too, for every $p$ with positive entries, by (4) and Lemma~\ref{lem:test}(b),(c). They suggest that $k^\gamma$ trees suffice if the squared bias of one tree is of order $k^{-\gamma}$. This agrees with our $Q$. It equals $K^g$ for the real number $K=(nL)^{1/(1+2g)}$ that balances $K^{-2g}$ and $K/(nL)$, and it is of order $K^g$ after rounding $K$. In their balanced model every cell is cut at each step, and the squared bias of one tree has the exponent $\alpha=\log_2(2d/(2d-1))$ \cite[Corollary~9]{arlot2014}. They conjecture that choosing cells by size is better and could reach the minimax rate \cite[Section~6.4]{arlot2014}. For constant fits and uniformly chosen axes, the worst squared bias of one tree does have a larger exponent, as $g>1/d>\alpha$. But by Propositions~\ref{prop:explicit} and~\ref{prop:bench} the forest still misses the rate. Genuer \cite{genuer2010} bounded the risk for $d=1$ and Lipschitz functions.

Mourtada, Ga\"iffas and Scornet proved that Mondrian forests with enough trees reach $n^{-4/(d+4)}$ on $[\varepsilon,1-\varepsilon]^d$ for functions with a Lipschitz gradient, and they proved a slower bound on the whole cube \cite[Theorem~3]{mourtada2020}. O'Reilly and Tran extended this to other stationary tessellations that are stable under iteration \cite[Theorem~13 and Corollary~14]{oreilly2021}. Cattaneo, Klusowski and Underwood combined Mondrian forests of several sizes to cancel leading terms of the bias at a point \cite[Theorem~4]{cattaneo2023}. For forests with midpoint cuts Klusowski proved an upper bound for the risk. Up to a factor that depends on the axis law, its variance term is $K/(n(\log K)^{(d_0-1)/2})$, where $d_0$ coordinates are active \cite[Theorem~2]{klusowski2018}. If $d_0=d$ and $\log K$ is of order $\log n$, this is of the same order as our term $K/(nL)$. The term $1/q$ for finite forests is in Scornet \cite[Theorem~3.3]{scornet2014}.

The exponents have relatives in the analysis of algorithms and in physics. For $d=2$ and the uniform axis law Mitra and Hassan computed the two-index moments of the volume-split partition in continuous time \cite[Equations~(7) and~(10)]{mitra2021}. Their exponent at the indices $(4,2)$ is $2-\sqrt2$, our $g$ for $d=2$ and constant fits. This gives a special case of (4). The moment is the mean square of the side $\ell_1$ of the leaf of a uniform point, and the squared error of one tree of exact leaf means at $f(x)=x_1$ is $\frac1{12}\mathbb E\ell_1^2$. With Lemma~\ref{lem:power}(b) for the change to a fixed $K$, and with the pairing in the proof of Lemma~\ref{lem:test}(c), it gives the lower bound $cK^{-2g}$ for the worst squared bias in (4) over $\mathcal F_2$, on the whole square, for constant fits and the uniform axis law. Mart\'inez, Panholzer and Prodinger found the mean cost of partial match queries in relaxed $K$-d trees \cite[Theorems~1 and~2]{martinez2001}. In the notation of Lemma~\ref{lem:sides}, if some but not all attributes are specified, its exponent is $1-a$, where $a\in(0,1)$ solves $D_u(a)=1$ for uniform $p$ and the indicator $u$ of the specified attributes. Curien and Joseph obtained a power of $x(1-x)$ as limit profile for quadtrees \cite[Theorem~1]{curien2011}, like the factors of our weights. Bertoin and Gnedin treat power sums of sizes in fragmentations \cite[Theorem~3]{bertoin2004}. None of them treats a regression risk for this rule. In searches dated January 1, 2027, we found no earlier proof of the risk orders, of \eqref{eq:limit} or of the failure of the example.

\section{Conventions and the exponents}\label{sec:conv}

Put $\kappa=(d-1)/2$, $\rho=(1/2-\varepsilon)/4$ with $\varepsilon=0$ for $D=E$, and $B=[1/2-\rho,1/2+\rho]^d$. This cube has positive distance from the boundary of $D$. The constants $c,C>0$ may change from line to line. They may depend on $d$, $\Lambda$ and $D$, and on what a statement fixes beforehand, such as an auxiliary function $a$, an index, a closed strip or a compact set of axis laws. They do not depend on $n$, $K$, $q$, a leaf, an ensemble or the function $f$ in a ball, and they depend on a varying $p$ only where a statement says so. For a box $\mathcal C$ with sides $\ell_i$ write $|\mathcal C|=\prod\ell_i$, and $\ell^u=\prod\ell_i^{u_i}$ for $u\in\mathbb C^d$. The projection onto the local model on $\mathcal C$ is
\[
  P_{\mathcal C}f(x)=\sum_{\nu\in\Lambda}\varphi_\nu(y(x))\int_Ef(a+\ell z)\varphi_\nu(z)\,dz,
\]
with $(\ell z)_i=\ell_iz_i$, so $\sup_{\mathcal C}|P_{\mathcal C}f|\le C\sup_{\mathcal C}|f|$. Write $\mathcal C(x)$ for the leaf containing $x$, and $V(x),\ell(x),y(x)$ for its volume, its sides and the local coordinates of $x$. Box boundaries are null sets.

The proof has three parts. First, Sections~\ref{sec:tagged}--\ref{sec:bias} prove (4). The mean over partitions of a function of the leaf of $x$ solves a linear equation after a Mellin transform in the mean of a Poisson number of splits, and a pole of its resolvent at $b$ gives the order $K^{-b}$ and the limit. Second, Section~\ref{sec:overlap} bounds the overlap of two independent partitions with the same $K$ and $p$, for $p$ in a compact set of laws with positive entries. In Section~\ref{sec:sample}, which passes from projections to fits, this controls the variance over the data of the mean of the trees over the partitions. A finite forest also has the variance of its trees given the data. Section~\ref{sec:upper} combines these bounds for the law $p^*$. Third, Section~\ref{sec:lower} bounds the risk of every ensemble from below in another way, with about $L$ dyadic grids as a test kernel.

Given the partition with $k$ leaves, the rule fixes the law of the next one, so it fixes the law of the partition with $K$ leaves. We realize the rule as follows. Let $(W_k,I_k,S_k)$, $k\ge1$, be independent triples of independent variables, with $W_k$ uniform on $E$, $I_k$ of law $p$ and $S_k$ uniform on $(0,1)$. Split $k$ cuts the box containing $W_k$ along axis $I_k$ at the fraction $S_k$.

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(1)}]
The function $\pi_i$ increases on $[0,1+r_i]$, $\pi_i(0)=0$, $\pi_i(1)>\frac12$, and $\pi_i(t)/t$ decreases. As $d\ge2$, $\sum_i\pi_i$ increases on $[0,1]$ from $0$ to a value above $1$, which gives $g$. The $b_i$ are real, since $(1+r_i)^2\ge4r_i$, and $b_i=0$ only if $p_i=0$. Some $p_i\le\frac12$, so $b=b(p)<1$. For all $i$ we have $p_i=\pi_i(b_i)\ge\pi_i(b)$. So $b>g$ would give $\sum p_i>1$, and $b=g$ forces $p=p^*$. Since $g<1$ is the smaller root for $p_i^*$, $b(p^*)=g$. We also record
\begin{equation}\label{eq:compare}
  p_i\ge\pi_i(b)\ge\frac bg\,p_i^*\qquad\text{for all }p\text{ and }i.\qedhere
\end{equation}
\end{proof}

\section{The leaf of a random point}\label{sec:tagged}

Let $X$ be uniform on $E$ and independent of the partition. Its leaf is the \emph{tagged cell}, and $V,\ell$ without argument are $V(X),\ell(X)$.

\begin{lemma}\label{lem:tagged}
At each split the tagged cell is cut with probability $V$, its current volume. Then an axis $i$ is drawn from $p$, a fraction $Z$ of side $i$ with density $2z$ is retained, and the retained end is a fair coin, all independent. Given this history $X$ is uniform in its cell. With $K\ge2$ leaves $V$ has the density $K(K-1)v(1-v)^{K-2}\le K^2v$. For $K\ge1$, $\mathbb EV=2/(K+1)$ and $\mathbb EV^{-1}=K$. For $s$ in a compact subset of $(-2,\infty)$, $\mathbb EV^s\le CK^{-s}$.
\end{lemma}
\begin{proof}
Argue by induction on the number of splits. If $X$ is uniform in its cell given the history, the next point $W_k$ falls in this cell with probability $V$, independently of the position of $X$. After a cut at the fraction $z$, $X$ lies in the lower part with probability $z$ and in the upper part with probability $1-z$, and is uniform there. So each end is retained with density $z$ in the retained fraction $z$. The leaf volumes evolve like the spacings of uniform points on $[0,1]$. Hence $V$ is a size-biased spacing of $K-1$ uniform points, and the moments $\Gamma(2+s)\Gamma(K+1)/\Gamma(K+1+s)$ are Beta integrals.
\end{proof}

\begin{lemma}\label{lem:sides}
For $u\in[0,U]^d$ and $a<2$ let $D_u(a)=\sum_l2p_l/(2+u_l-a)$. Let $0\le a\le a_0<1$. The constants depend only on $a_0,U,d$, in \textup{(b)} also on $\rho$, and not on $p$.
\textup{(a)}~If $D_u(a)\le1$, then $\mathbb E\ell^u\le CK^{-a}$ and $\mathbb E[\ell^u/V]\le CK^{1-a}$.
\textup{(b)}~If $D_u(a)=1$, then $\mathbb E[\ell^u\mathbf 1\{X\in B\}]\ge cK^{-a}$.
\end{lemma}
\begin{proof}
Give each cut of the tagged cell along axis $l$ the weight $Z^{u_l-a}$, and let $\mathbb E_*$ be the expectation with the product of these weights, which is $\ell^uV^{-a}$. So $\mathbb E[\ell^uH]=\mathbb E_*[V^aH]$. The mean weight of a cut is $D_u(a)\le1$, so $\mathbb E_*$ has mass at most one. Let $M_s(k)=\mathbb E_*[V^s]$ at $k$ leaves. Conditioning on the next split,
\begin{equation}\label{eq:moment}
  M_s(k+1)=M_s(k)-(1-D_u(a-s))M_{s+1}(k).
\end{equation}

(a) We have $D_u(a-1)\le1-c_1$ with $c_1=1/(3+U)$, and $M_1^2\le M_2$. So \eqref{eq:moment} with $s=1$ gives $1/M_1(k+1)\ge1/M_1(k)+c_1$, and $M_1(k)\le C/k$. By H\"older $M_s(k)\le Ck^{-s}$ for $0\le s\le1$, in particular $\mathbb E\ell^u=M_a(K)\le CK^{-a}$. For $0<t\le1$, $D_u(a+t)\le C$, so \eqref{eq:moment} with $s=-t$ gives $M_{-t}(K)\le1+C\sum_{k<K}M_{1-t}(k)$. For $t=1$ this is $M_{-1}(K)\le CK$, and for $t=1-a$ it is $\mathbb E[\ell^u/V]=M_{a-1}(K)\le CK^{1-a}$.

(b) Now $\mathbb E_*$ is a probability. Under it a cut uses axis $l$ with probability $2p_l/\alpha_l$, $\alpha_l=2+u_l-a$, and then the retained fraction has density $\alpha_lz^{\alpha_l-1}$. By (a) and Markov, $c_2/K\le V\le C_2/K$ except with small probability. For each axis $l$ draw in advance the (fraction, end) pairs of the first two cuts along $l$. Let $\mathsf G$ be the event that for all $l$ the first keeps the lower end with $z_1\in(\frac12+\frac\rho4,\frac12+\frac{3\rho}4)$ and the second keeps the upper end with $z_2\in(\rho,2\rho)$. Its probability is bounded below. On $\mathsf G$, a side cut at least twice lies in $[\frac12-\rho,\frac12+\rho]$, because $z_1(1-z_2)\ge\frac12-\rho$, and a side cut at most once has at least the share $\rho$ of its length there. So $\Pr(X\in B\mid\text{history})\ge\rho^d$ on $\mathsf G$. Hence $\mathbb E[\ell^u\mathbf1\{X\in B\}]=\mathbb E_*[V^a\mathbf1\{X\in B\}]\ge cK^{-a}$.
\end{proof}

\section{Excluded powers and a test function}\label{sec:test}

Let $\mathcal N$ be the set of minimal elements of $\{0,1,\dots\}^d\setminus\Lambda$. It is finite, contains all $r_ie_i$, and $\nu_i\le r_i$ for $\nu\in\mathcal N$. In this section $b=b(p)$, and $p$ may have zero entries unless we say otherwise.

\begin{lemma}\label{lem:excluded}
For $\nu\notin\Lambda$, $D_{2\nu}(b)\le1$ and $D_\nu(b/2)\le1$. If $p$ has positive entries, then $D_{2\nu}(b)=1$ only for $\nu=r_ie_i$ with $i\in J$, and $D_\nu(b/2)<1$. For $i\in J$ always $D_{2r_ie_i}(b)=1$.
\end{lemma}
\begin{proof}
Clearing denominators shows, for $0\le t<2$,
\begin{equation}\label{eq:root}
  D_{2r_ie_i}(t)\le1\iff\pi_i(t)\le p_i,
\end{equation}
with equality on both sides together. Let $\nu=ke_i$, so $k\ge r_i$. As $D_{2ke_i}(b)$ decreases in $k$, strictly if $p_i>0$, the claims on $D_{2\nu}$ follow from $\pi_i(b)\le p_i$. Let $\nu$ have two nonzero entries. The inequality $D_m(b)\le1$ is equivalent to $\sum_ip_im_i/(2+m_i-b)\ge b/2$, which is clear for $b=0$. For $b>0$ and $m=2\nu$ each $i$ with $\nu_i>0$ has $p_i\ge\pi_i(b)>b/2$ and $m_i/(2+m_i-b)>\frac12$, so two terms together exceed $b/2$. Finally $D_\nu(b/2)=\sum p_l\int_0^12z^{1+\nu_l-b/2}dz\le D_{2\nu}(b)^{1/2}$ by Cauchy--Schwarz. If all $p_l>0$, equality with value $1$ would need $\nu_l=b/2<\frac12$ for all $l$, so $\nu=0\in\Lambda$.
\end{proof}

\begin{lemma}\label{lem:test}
\textup{(a)}~For $f\in\mathcal F_{2R}$ and every box, $\sup_{\mathcal C}|f-P_{\mathcal C}f|\le C\sum_{\nu\in\mathcal N}\ell^\nu$.
\textup{(b)}~For $f\in\mathcal F_{2R}$, all $K$ and all $p$, $\mathbb E\|(I-P)f\|^2\le CK^{-b}$.
\textup{(c)}~There are $h\in C^\infty\cap\mathcal F_{2R}$, supported in the interior of $D$, and $c>0$ such that for all $K$ and $p$
\[
  \mathbb E\|(I-P)h\|_D^2\ge cK^{-b},\qquad\langle h,(I-F_{K,p})h\rangle\ge cK^{-b}.
\]
\end{lemma}
\begin{proof}
(a) We have $f-P_{\mathcal C}f=(I-P_{\mathcal C})(f-w)$ for all $w$ in the local model. Take for $w$ the terms with index in $\Lambda$ of the Taylor polynomial of order $2R-1$ at the lower corner. Each other term is at most $C\ell^u$ with $u\ge\nu$ for some $\nu\in\mathcal N$, and the remainder is at most $C\sum_i\ell_i^{2R}\le C\sum_i\ell_i^{r_i}$.

(b) By (a) the left side is at most $C\sum_{\nu\in\mathcal N}\mathbb E\ell^{2\nu}$. Use Lemmas~\ref{lem:sides}(a) and~\ref{lem:excluded}.

(c) Let $B'=[\frac12-2\rho,\frac12+2\rho]^d$. Take a smooth $\chi$ with $\chi=1$ on $B'$, supported in $[\frac12-3\rho,\frac12+3\rho]^d$, and $h=c_0\chi\sum_ix_i^{r_i}$ with small $c_0>0$. Let a box $\mathcal C$ meet $B$ and put $\mathcal C'=\mathcal C\cap B'$. The sides of $\mathcal C'$ are $s_i\ge\rho\ell_i$. In the Legendre basis of $\mathcal C'$ the function of degree $r_i$ in $x_i$ and degree $0$ in the other variables is orthogonal to the local model, as $\nu_i<r_i$ for $\nu\in\Lambda$. Its coefficient in $h$ is $c_0\sigma_{r_i}s_i^{r_i}$ with $\sigma_r=\int_0^1z^r\phi_r(z)\,dz>0$. So for every $w$ in the local model
\[
  \int_{\mathcal C'}|h-w|^2\ge c_0^2|\mathcal C'|\sum_i\sigma_{r_i}^2s_i^{2r_i}\ge c|\mathcal C|\sum_i\ell_i^{2r_i}.
\]
Sum over the boxes that meet $B$ and average. This gives $\mathbb E\|(I-P)h\|_D^2\ge c\,\mathbb E[\ell_i^{2r_i}\mathbf1\{X\in B\}]$ for every $i$. For $i\in J$ use Lemmas~\ref{lem:excluded} and~\ref{lem:sides}(b). As $I-P$ is an orthogonal projection, $\langle h,(I-F)h\rangle=\mathbb E\|(I-P)h\|^2$.
\end{proof}

\section{Operators for one coordinate}\label{sec:operators}

For $v\in\mathbb C$ with $\sigma=\mathrm{Re}\,v>-1$ define on $L^2(0,1)$
\begin{gather*}
  \mathcal L_va(x)=\int_x^1t^va(x/t)\,dt=x^{v+1}\int_x^1\frac{a(y)}{y^{v+2}}\,dy,\\
  \mathcal R_va(x)=(1-x)^{v+1}\int_0^x\frac{a(y)}{(1-y)^{v+2}}\,dy,
\end{gather*}
and $T_v=\mathcal L_v+\mathcal R_v$. They describe a cut of one side, and $\mathcal R_v$ is the reflection of $\mathcal L_v$. Put $h_\sigma=1/(\sigma+3/2)$, $\lambda_k(v)=2/(v+2+k)$ and $\mu_k(a)=\int_0^1x^ka(x)\,dx$. Let $H_j$ be the space of $a\in L^2(0,1)$ with $\mu_k(a)=0$ for $k<j$.

\begin{lemma}\label{lem:split}
\textup{(a)}~$\|\mathcal L_v\|,\|\mathcal R_v\|\le h_\sigma$, $\|T_va\|_\infty\le2\|a\|_\infty/(1+\sigma)$, and $T_v$ is analytic in $v$. \textup{(b)}~$\mu_k(T_va)-\lambda_k(v)\mu_k(a)$ is a linear combination of the $\mu_m(a)$ with $m<k$. So $T_v$ maps $H_j$ into itself, and in the basis $(\phi_k)$ it is triangular with diagonal entries $\lambda_k(v)$.
\end{lemma}
\begin{proof}
(a) The function $a(x/t)\mathbf1\{x<t\}$ has norm $t^{1/2}\|a\|$, and $\int_0^1t^{\sigma+1/2}dt=h_\sigma$. (b) By Fubini $\mu_k(\mathcal L_va)=\mu_k(a)/(v+2+k)$ and $\mu_k(\mathcal R_va)=\int_0^1t^{v+1}\int_0^1(1-t+ty)^ka(y)\,dy\,dt$. In the latter the term with $y^k$ gives the same value, and the others contain lower moments.
\end{proof}

\begin{lemma}[Powers]\label{lem:powers}
Let $I\subset(-1,\infty)$ be a compact interval, $j\ge0$ and $\gamma>0$. There is $C=C(I,j,\gamma)$ such that for $\mathrm{Re}\,v=\sigma\in I$ and all $m\ge0$, on $H_j$,
\[
  \|T_v^m\|\le C\bigl(\max(h_\sigma,|\lambda_j(v)|)+\gamma\bigr)^m .
\]
\end{lemma}
\begin{proof}
Let $\tau=\mathrm{Im}\,v$.

\emph{Large $|\tau|$.} The kernel of $\mathcal L_v\mathcal R_v$ at $(x,s)$ is $x^{v+1}(1-s)^{-v-2}$ times $\int_{\max(x,s)}^1y^{-v-2}(1-y)^{v+1}dy$. With $z=\log((1-y)/y)$ and $H=\log((1-\max(x,s))/\max(x,s))$ this integral is $\int_{-\infty}^He^{i\tau z}A(z)\,dz$, $A(z)=e^{(\sigma+2)z}/(1+e^z)$, where $0<A'\le(\sigma+2)A$. Integrating by parts bounds it by $2A(H)/|\tau|\le(2(\sigma+2)/|\tau|)\int_{-\infty}^HA$. So $\|\mathcal L_v\mathcal R_v\|\le C|\tau|^{-1}\|\mathcal L_\sigma\mathcal R_\sigma\|\le Ch_\sigma^2/|\tau|$, and the same holds for $\mathcal R_v\mathcal L_v$. Expand $T_v^m$ into $2^m$ words. All but at most two contain different neighbours, so $\|T_v^m\|\le h_\sigma^m(2+2^mC/|\tau|)$. Choose $m_0$ with $3^{1/m_0}h_\sigma\le h_\sigma+\gamma$ on $I$, and then $\tau_0$ with $2^{m_0}C\le\tau_0$. For $|\tau|\ge\tau_0$ this gives $\|T_v^{m_0}\|\le(h_\sigma+\gamma)^{m_0}$, and the claim follows by blocks of length $m_0$.

\emph{Bounded $|\tau|\le\tau_0$.} Let $\chi_1,\chi_2$ be the indicators of $(0,\frac12)$ and $(\frac12,1)$. The operator $\chi_1\mathcal L_v\chi_1+\chi_2\mathcal R_v\chi_2$ has norm at most $h_\sigma$, as its parts act on orthogonal spaces. The rest of $T_v$ has a bounded kernel that depends continuously on $v$. So these rests form a compact family of compact operators, and for some $M>j$ we have $\|T_v\|\le h_\sigma+\gamma/3$ on $H_M$ for all $v$ considered. In the decomposition of $H_j$ into the lines of $\phi_j,\dots,\phi_{M-1}$ and $H_M$, Lemma~\ref{lem:split}(b) gives $T_v=\Omega_0+\Omega_1$ with $\Omega_0$ block diagonal, $\|\Omega_0\|\le\beta:=\max(h_\sigma,|\lambda_j(v)|)+\gamma/3$, and $\Omega_1$ bounded and strictly lower triangular. Products with more than $M-j$ factors $\Omega_1$ vanish. So $\|T_v^m\|\le C(1+m)^{M-j}\beta^m\le C'(\beta+2\gamma/3)^m$.
\end{proof}

\begin{lemma}[First eigenline]\label{lem:eigen}
Let $|\lambda_j(v_0)|>h_{\mathrm{Re}\,v_0}$. For $v$ near $v_0$ there is $\eta_v\in H_j$, analytic in $v$, with $T_v\eta_v=\lambda_j(v)\eta_v$ and $\mu_j(\eta_v)=1$. The projection $\Pi_va=\mu_j(a)\eta_v$ of $H_j$ commutes with $T_v$ and has kernel $H_{j+1}$. For real $v>j-1$ we have $\lambda_j(v)>h_v$, and $\eta_v$ is a multiple of $(d/dx)^j[x(1-x)]^{(v+j)/2}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:powers} the inverse $(\lambda_j-T_v|_{H_{j+1}})^{-1}$ is a Neumann series, uniformly near $v_0$. For fixed $\eta_0\in H_j$ with $\mu_j(\eta_0)=1$ we have $(T_v-\lambda_j)\eta_0\in H_{j+1}$, and $\eta_v=\eta_0+(\lambda_j-T_v|_{H_{j+1}})^{-1}(T_v-\lambda_j)\eta_0$ has the stated properties. It is unique.

Let $v>j-1$ be real, $a=v+j$ and $\psi=[x(1-x)]^{a/2}$. The substitution $w=(1-y)/y$ gives $\mathcal L_a\psi=(1-x)\psi/(1+a/2)$, and by reflection $T_a\psi=2\psi/(2+a)$. The derivatives of $\psi$ up to order $j-1$ vanish at $0$ and $1$, and $(\psi(x/t))'=t^{-1}\psi'(x/t)$. So $T_v\psi^{(j)}=(T_a\psi)^{(j)}=\lambda_j(v)\psi^{(j)}$. Here $\psi^{(j)}\in L^2$, as $(v-j)/2>-\frac12$, and by parts $\psi^{(j)}\in H_j$ and $\mu_j(\psi^{(j)})=(-1)^jj!\int\psi\ne0$.
\end{proof}

\section{The averaged leaf}\label{sec:transform}

For $j\in\{0,1,\dots\}^d$ let $H_j=\bigotimes_lH_{j_l}\subset L^2(E)$, and let $T_v^{(l)}$ be $T_v$ in the variable $x_l$. For $v\in\mathbb C^d$ with $\mathrm{Re}\,v_l>-1$ put
\[
  \mathcal A=\sum_lp_lT^{(l)}_{v_l},\qquad B_l=\max\bigl(h_{\mathrm{Re}\,v_l},|\lambda_{j_l}(v_l)|\bigr).
\]

\begin{lemma}\label{lem:resolvent}
\textup{(a)}~For $\mathrm{Re}\,v_l$ in a compact subset of $(-1,\infty)$ and $\gamma>0$, $\|\mathcal A^m\|\le C(\sum_lp_lB_l+\gamma)^m$ on $H_j$, with $C$ independent of $p$ and $\mathrm{Im}\,v$. \textup{(b)}~Let $p$ run through a compact set of laws with positive entries, and let $v^0$ have real $\lambda_{j_l}(v^0_l)>h_{\mathrm{Re}\,v^0_l}$ with $\sum p_l\lambda_{j_l}(v^0_l)=1$. Near $v^0$, where the denominator is not $0$,
\[
  (I-\mathcal A)^{-1}=\frac{\bigotimes_l\Pi_{v_l}}{1-\sum_lp_l\lambda_{j_l}(v_l)}+\mathcal S_v\quad\text{on }H_j,
\]
with $\mathcal S_v$ analytic and uniformly bounded.
\end{lemma}
\begin{proof}
(a) The $T^{(l)}$ commute. Expand $\mathcal A^m$ by the multinomial formula and use Lemma~\ref{lem:powers}. (b) Split $H_j$ with the projections $\Pi_{v_l}$ and $I-\Pi_{v_l}$. On the product of the eigenlines $\mathcal A$ is the scalar $\sum p_l\lambda_{j_l}(v_l)$. On each other summand some factor is $H_{j_l+1}$, where Lemma~\ref{lem:powers} has $\max(h,|\lambda_{j_l+1}|)$, which is smaller than $\lambda_{j_l}$ at $v^0$. As $p_l$ is bounded below, the Neumann series of $(I-\mathcal A)^{-1}$ converges uniformly there.
\end{proof}

Fix a bounded product $a=\bigotimes a_l\in H_j$ and $u\in\mathbb C^d$ of one of two kinds. In case $\alpha=0$, $u\in[0,\infty)^d$ and $u\ne0$. In case $\alpha=\frac12$, $u_l=-\frac12+i\theta_l$ with $\theta\in\mathbb R^d$, $j=0$ and $a=1$. For $N\ge0$ splits let $U_N(x)=\mathbb E[\ell(x)^ua(y(x))]$, and let $U(t)=e^{-t}\sum_Nt^NU_N/N!$ be its average over a Poisson number of splits. Put $\mathcal A_z=\sum_lp_lT^{(l)}_{u_l-z}$.

\begin{lemma}\label{lem:power}
Let $\Delta$ be the difference in $N$ and $k\ge0$. \textup{(a)}~$U_N\in H_j$ and $\|\Delta^kU_N\|\le C(1+N)^{\alpha-k}$. \textup{(b)}~$\|U^{(k)}(t)\|\le C(1+t)^{\alpha-k}$ and $\|U_N-U(N)\|\le C(1+N)^{\alpha-1}$. \textup{(c)}~If $\alpha=0$ and $p$ is in a compact set of laws with positive entries, $\|U(t)\|\le C(1+t)^{-c_0}$ for some $c_0>0$. The constants depend on $k$ and $a$, in \textup{(c)} also on $u$ and the set. For $\alpha=\frac12$ they depend neither on $\theta$ nor on $p$.
\end{lemma}
\begin{proof}
(a) A split changes the box of $x$ with probability $V$, and then the mean of $\ell^ua(y)$ becomes $\ell^u(\mathcal A_0a)(y)$. Iterating, $\Delta^kU_N=\mathbb E[\ell^{u+k\mathbf 1}\tilde a_k(y)]$ with $\tilde a_k=(\mathcal A_{1-k}-I)\cdots(\mathcal A_0-I)a$, where $\mathbf 1=(1,\dots,1)$. By Lemma~\ref{lem:split}, $\tilde a_k\in H_j$ and $\|\tilde a_k\|_\infty\le5^k\|a\|_\infty$. So $U_N=\sum_k\binom Nk\tilde a_k\in H_j$, and by Jensen and Lemma~\ref{lem:tagged} $\|\Delta^kU_N\|^2\le C\,\mathbb EV^{2k-2\alpha}\le C(1+N)^{2\alpha-2k}$.

(b) $U^{(k)}(t)=\mathbb E\,\Delta^kU_M$ with $M$ Poisson of mean $t$. For the second bound let $M$ have mean $N$ and expand $U_M$ at $N$ to first order. The linear term has mean $0$, and the second differences give $C\,\mathbb E(M-N)^2(1+N)^{\alpha-2}$. Large deviations of $M$ are exponentially unlikely.

(c) $D_{2u}(0)<1$ uniformly, so $D_{2u}(c')\le1$ for some $c'>0$. Use $\|U_N\|^2\le C\,\mathbb E\ell^{2u}$ and Lemma~\ref{lem:sides}(a).
\end{proof}

\begin{lemma}[Transform]\label{lem:mellin}
For $\alpha=0$ let $p$ have positive entries and put $W=U$, $w=-U'$. For $\alpha=\frac12$ put $W=U-1$, $w=U'(0)-U'$. Let $\mathcal MW(z)=\int_0^\infty t^{z-1}W(t)\,dt$ and $\mathcal G=\mathcal Mw$. For $0<\mathrm{Re}\,z<c_0$, respectively $-1<\mathrm{Re}\,z<-\frac12$,
\[
  (I-\mathcal A_z)\,\mathcal MW(z)=\mathcal G(z).
\]
$\mathcal G$ is analytic for $0<\mathrm{Re}\,z<1$, respectively $-1<\mathrm{Re}\,z<0$. On closed substrips $\|\mathcal G(z)\|\le C_m(1+|\mathrm{Im}\,z|)^{-m}$ for all $m$, for $\alpha=\frac12$ uniformly in $\theta$ and $p$.
\end{lemma}
\begin{proof}
Cut $E$ first, along axis $l$. The child of volume $s$ that contains $x$ receives a binomial number of the next $N$ splits, with parameter $s$, and inside it the rule is the original one. For a Poisson number of mean $t$ this says
\[
  U'(t)+U(t)=\sum_lp_l\sum\int_0^1s^{u_l}U(st)_{[l,s]}\,ds,
\]
where the inner sum is over the children $[0,s]$ and $[1-s,1]$ of side $l$, and $U(\cdot)_{[l,s]}$ is $U$ rescaled to the child in the variable $x_l$ and $0$ off it. For $\alpha=\frac12$ subtract the same relation at $t=0$, $U'(0)+1=\mathcal A_01$. As $\int t^{z-1}W(st)\,dt=s^{-z}\mathcal MW(z)$, Fubini gives the equation. The integrals converge by Lemma~\ref{lem:power}. By the same lemma $(t\,d/dt)^mw$ is $O(1)$ at $0$ and $O(1/t)$ at $\infty$ for $\alpha=0$, and $O(t)$ at $0$ and $O(1)$ at $\infty$ for $\alpha=\frac12$. Integrating by parts $m$ times gives the decay.
\end{proof}

If $(I-\mathcal A_z)^{-1}$ is bounded on a line $\mathrm{Re}\,z=s_0$ in the first strip, Mellin inversion recovers $W$. If it is meromorphic up to a line $\mathrm{Re}\,z=s_1>s_0$ in the domain of $\mathcal G$, with finitely many poles, none on that line, and bounded for large $|\mathrm{Im}\,z|$, then
\begin{equation}\label{eq:shift}
\begin{aligned}
  W(t)={}&\frac1{2\pi i}\int_{\mathrm{Re}\,z=s_1}t^{-z}(I-\mathcal A_z)^{-1}\mathcal G(z)\,dz\\
  &-\sum\mathrm{Res}\bigl[t^{-z}(I-\mathcal A_z)^{-1}\mathcal G(z)\bigr].
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:asym}
Let $\alpha=0$, $j_l\le u_l$, $p$ with positive entries, $0<\beta<1$, and $m=u+j$ with $D_m(\beta)\le1$. There are $\delta>0$, $C$ and $H\in L^2(E)$ with $\|U_{K-1}-K^{-\beta}H\|\le CK^{-\beta-\delta}$ for $K\ge1$. If $D_m(\beta)<1$, then $H=0$, and $\delta,C$ are uniform over compact sets of such pairs $(p,\beta)$. If $D_m(\beta)=1$, then $H$ is a multiple of $\prod_l(d/dx_l)^{j_l}[x_l(1-x_l)]^{(u_l-\beta+j_l)/2}$.
\end{lemma}
\begin{proof}
Here $v_l=u_l-z$, and $\sum p_l\lambda_{j_l}(u_l-t)=D_m(t)$ for real $t$. For $t<1$, $\lambda_{j_l}(u_l-t)>h_{u_l-t}$, since $1+u_l-j_l-t>0$. So $\sum_lp_lB_l\le D_m(\mathrm{Re}\,z)$, which increases in $\mathrm{Re}\,z$. Start on a line $\mathrm{Re}\,z=s_0<\min(c_0,\beta/2)$, where Lemma~\ref{lem:resolvent}(a) bounds the inverse.

If $D_m(\beta)<1$, then $D_m(\beta+\delta)<1$ for a small $\delta$. The inverse is bounded up to $\mathrm{Re}\,z=\beta+\delta$, and \eqref{eq:shift} has no residues, so $\|U(t)\|\le Ct^{-\beta-\delta}$.

Let $D_m(\beta)=1$. Outside a small disc around $\beta$, $\sum_lp_lB_l$ stays below $1$ by a margin for $s_0\le\mathrm{Re}\,z\le\beta$, because there $\mathrm{Re}\,z$ is smaller than $\beta$ by a margin, or $|\mathrm{Im}\,z|$ is not small and $|2+m_l-z|$ exceeds $2+m_l-\beta$ by a margin. As $B_l$ is Lipschitz in $\mathrm{Re}\,z$ uniformly in $\mathrm{Im}\,z$, this persists up to $\mathrm{Re}\,z=\beta+\delta$. In the disc use Lemma~\ref{lem:resolvent}(b). The function $1-D_m$ has a simple zero at $\beta$ and no other in the disc. So \eqref{eq:shift} gives $U(t)=t^{-\beta}\bigl(\bigotimes_l\Pi_{u_l-\beta}\bigr)\mathcal G(\beta)/D_m'(\beta)+O(t^{-\beta-\delta})$, and the range of the projection is given by Lemma~\ref{lem:eigen}. In both cases pass to $U_{K-1}$ with Lemma~\ref{lem:power}(b).
\end{proof}

\section{The bias of the infinite forest}\label{sec:bias}

In this section $p$ has positive entries, $b=b(p)\in(0,1)$, $J=J(p)$ and $F=F_{K,p}$.

\begin{lemma}\label{lem:bias}
\textup{(a)}~$\|(I-F)f\|\le CK^{-b}$ for $f\in\mathcal F_{2R}$, with $C=C(p)$. \textup{(b)}~For $0<\eta\le1$ there are $\delta,C>0$, depending on $p,\eta$, and for each $f\in\mathcal F_{2R,\eta}$ a function $\Xi f\in L^2(E)$ with $\|K^b(I-F)f-\Xi f\|\le CK^{-\delta}$. \textup{(c)}~On a compact set of laws with positive entries there are $\delta_0,C>0$ with $\|(I-F_{K,p})f\|\le CK^{-b/2-\delta_0}$ for $f\in\mathcal F_{2R}$.
\end{lemma}
\begin{proof}
Expand $f(z)$ for $z\in \mathcal C(x)$ by Taylor's formula at the query point $x$, through order $M$. With local coordinates $z=a+\ell w$, $(z-x)^u=\ell^u(w-y)^u$. This monomial vanishes at $w=y$ for $u\ne0$ and has Legendre terms of degrees $\nu\le u$ only. So
\[
\begin{aligned}
  (I-F)f(x)={}&\sum_{|u|\le M}\frac{\partial^uf(x)}{u!}\sum_{\nu\le u,\,\nu\notin\Lambda}\mathbb E[\ell^ua_{u,\nu}(y)]\\
  &+\mathbb E[(I-P_{\mathcal C(x)})\mathrm{rem}](x),
\end{aligned}
\]
$a_{u,\nu}(y)=\prod_l\phi_{\nu_l}(y_l)\int_0^1(w-y_l)^{u_l}\phi_{\nu_l}(w)\,dw$. The integral is a polynomial in $y_l$ of degree at most $u_l-\nu_l$. So the $l$-th factor lies in $H_{j_l}$, $j_l=\max(2\nu_l-u_l,0)$, and $m=u+j=\max(u,2\nu)$ in each coordinate. By Lemma~\ref{lem:excluded}, $D_m(b)\le D_{2\nu}(b)\le1$, with equality only if $m=2\nu$ and $\nu=r_ie_i$, $i\in J$, that is, $\nu=r_ie_i$ and $u=ke_i$ with $r_i\le k\le2r_i$.

(a) Let $M=2R-1$. The remainder contributes at most $C\sum_l\mathbb E[\ell_l^{2R}]$, and $D_{2Re_l}(b)\le D_{2r_le_l}(b)\le1$. Bound every term by Lemma~\ref{lem:asym}.

(b) Let $M=2R$. The remainder contributes at most $C\sum_l\mathbb E[\ell_l^{2R+\eta}]$, and $D_{(2R+\eta)e_l}(b)<1$. By Lemma~\ref{lem:asym} it is $O(K^{-b-\delta})$, as are all terms with $D_m(b)<1$. The others converge after multiplication by $K^b$.

(c) By Lemma~\ref{lem:test}(a), $|(I-F)f(x)|\le C\sum_{\nu\in\mathcal N}\mathbb E[\ell(x)^\nu]$. By Lemma~\ref{lem:excluded}, $D_\nu(b/2)<1$. Use the strict case of Lemma~\ref{lem:asym} with $u=\nu$, $j=0$, $\beta=b/2$, uniformly.
\end{proof}

\begin{lemma}\label{lem:limit}
$\Xi f=\sum_{i\in J}c_i(-1)^{r_i}\partial_i^{r_i}(w_i\partial_i^{r_i}f)$ almost everywhere, with $c_i>0$ that depend only on $d,\Lambda,p,i$.
\end{lemma}
\begin{proof}
For $i\in J$, Lemma~\ref{lem:asym} with $u=2r_ie_i$, $j=0$, $a=1$ gives $K^b\mathbb E[\ell_i(x)^{2r_i}]\to d_iw_i(x)$ in $L^2(E)$, and $d_i>0$ by Lemma~\ref{lem:sides}(b).

Let $f\in\mathcal F_{2R,\eta}$ and let $\psi$ be smooth with compact support in the open cube, scaled so that $\psi\in\mathcal F_{2R}$. Then $\langle\psi,(I-F)f\rangle=\mathbb E\langle(I-P)\psi,(I-P)f\rangle$. On a leaf with lower corner $a$ the main part of $(I-P_{\mathcal C})f$ is
\[
  \sum_{i\in J}\frac{\partial_i^{r_i}f(a)}{r_i!}\,\sigma_{r_i}\ell_i^{r_i}\phi_{r_i}(y_i).
\]
The rest consists of projected Taylor terms $C\ell^u$ with $u\notin\Lambda$, $u\ne r_ie_i$ for $i\in J$, and of a remainder $C\sum_l\ell_l^{2R}$. By Lemma~\ref{lem:excluded} these have $D_{2u}(b)<1$ and $D_{4Re_l}(b)<1$. So by Lemma~\ref{lem:sides}(a) the rest has mean squared norm $O(K^{-b-\delta})$, and the main part has $O(K^{-b})$. The same holds for $\psi$, so products with a rest are $o(K^{-b})$. The $\phi_{r_i}(y_i)$ are orthogonal on the leaf for different $i$. Replacing $a$ by the integration point costs $C\sum_l\mathbb E[\ell_i^{2r_i}\ell_l]=o(K^{-b})$. Hence, with $c_i=d_i\sigma_{r_i}^2/(r_i!)^2$,
\[
  K^b\langle\psi,(I-F)f\rangle\to\sum_{i\in J}c_i\int_Ew_i\,\partial_i^{r_i}f\,\partial_i^{r_i}\psi .
\]
Integrate by parts inside the cube. The function in the lemma is in $L^2(E)$, because the exponents of $x_l$ and $1-x_l$ in its terms are at least $-b/2>-\frac12$. So by Lemma~\ref{lem:bias}(b) it is $\Xi f$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(4)}]
Lemmas~\ref{lem:bias}(b) and~\ref{lem:limit} give \eqref{eq:limit}. With $B_K=I-F_K$ the error of the extrapolation is $(2^bB_{2K}f-B_Kf)/(2^b-1)$, and the leading terms of $2^bB_{2K}f$ and $B_Kf$ cancel. The upper bound for the supremum is Lemma~\ref{lem:bias}(a). For the lower bound, $h$ in Lemma~\ref{lem:test}(c) is supported in $D$, so $cK^{-b}\le\langle h,(I-F_K)h\rangle\le\|h\|\,\|(I-F_K)h\|_D$.
\end{proof}

\section{The overlap of two partitions}\label{sec:overlap}

Let $Q_{K,p}(x,z)=\mathbb E[\mathbf 1\{z\in \mathcal C(x)\}/V(x)]$. 

\begin{lemma}\label{lem:frequency}
For $p$ in a compact set of laws with positive entries there are $c,C>0$ such that for all $\theta\in\mathbb R^d$ with $\theta_d=0$ and all $K\ge2$
\[
  \bigl\|\mathbb E[V(\cdot)^{-1/2}\ell(\cdot)^{i\theta}]\bigr\|\le CK^{1/2}e^{-c\min(|\theta|^2,1)\log K}.
\]
\end{lemma}
\begin{proof}
The function is $U_{K-1}$ in case $\alpha=\frac12$. For $z=s+it$ we have $B_l=\max\bigl(\frac1{1-s},\frac2{|3/2-s+i(\theta_l-t)|}\bigr)$.

\emph{Away from the pole.} On the initial line $s=-\frac34$ all $B_l\le\frac89$. For $-\frac34\le s\le-\frac12$ both entries are at most $1$, and $\sum_lp_lB_l$ is below $1$ by a margin outside any neighbourhood of $(z,\theta)=(-\frac12,0)$. Indeed it is so if $s$ is smaller than $-\frac12$ by a margin or if some $|\theta_l-t|$ is not small, and as $\theta_d=0$ one of these holds. By the Lipschitz bound in $s$ the margin persists slightly to the right of $s=-\frac12$.

\emph{Near the pole.} At $z=-\frac12$, $\theta=0$ we have $v=0$ and $\lambda_0(0)=1>h_0=\frac23$. By Lemma~\ref{lem:resolvent}(b) the inverse has the denominator $1-\sum_l2p_l/(\frac32+i\theta_l-z)$. With $z=-\frac12+\zeta$ and $w_l=\zeta-i\theta_l$ it vanishes if $\sum_lp_lw_l/(2-w_l)=0$, that is
\[
  \zeta=i\bar\theta-\sum_l\frac{p_lw_l^2}{2-w_l},\qquad\bar\theta=\sum_lp_l\theta_l .
\]
For small $\theta$ this fixed point equation has exactly one solution in a fixed disc, and
\[
  \zeta=i\bar\theta+\tfrac12\sum_lp_l(\theta_l-\bar\theta)^2+O(|\theta|^3).
\]
Since $\theta_d=0$, the variance is at least $p_d\sum_{l<d}p_l\theta_l^2$, so $c_1|\theta|^2\le\mathrm{Re}\,\zeta\le C_1|\theta|^2$ with fixed $c_1,C_1>0$. The zero is simple, as the derivative of the denominator is close to $-\frac12$.

\emph{Contour.} Let $\theta_1>0$ be small, $\delta_1=2C_1\theta_1^2$ and $\delta_2=\frac12c_1\theta_1^2$. Outside a fixed neighbourhood of $(-\frac12,0)$ the margin persists up to $\mathrm{Re}\,z=-\frac12+\delta_1$. For $|\theta|\le\theta_1$ shift in \eqref{eq:shift} to $\mathrm{Re}\,z=-\frac12+\delta_1$. The only pole passed is $-\frac12+\zeta$, at distance at least $C_1\theta_1^2$ from the new line, so $\|W(t)\|\le C(t^{1/2-\delta_1}+t^{1/2-c_1|\theta|^2})$ for $t\ge1$. For $|\theta|\ge\theta_1$ shift to $\mathrm{Re}\,z=-\frac12+\delta_2$. In the neighbourhood the only zero of the denominator now has real part at least $-\frac12+2\delta_2$. So no pole is passed, and $\|W(t)\|\le Ct^{1/2-\delta_2}$. All constants are uniform in $\theta$ by Lemmas~\ref{lem:resolvent}--\ref{lem:mellin}. Finally $\|U_{K-1}-1-W(K-1)\|\le CK^{-1/2}$.
\end{proof}

\begin{lemma}[Overlap]\label{lem:overlap}
For $p$ in a compact set of laws with positive entries and all $K\ge1$, $\iint Q_{K,p}^2\,dx\,dz\le CK/(1+\log K)^\kappa$.
\end{lemma}
\begin{proof}
For $K=1$ we have $Q_{K,p}=1$. Let $K\ge2$. For two independent partitions with leaves $\mathcal C,\mathcal C'$ at $x$, of volumes $V,V'$ and sides $\ell,\ell'$, the integral is $\int\mathbb E[|\mathcal C\cap\mathcal C'|/(VV')]\,dx$. Here
\[
  |\mathcal C\cap\mathcal C'|\le\prod_l\min(\ell_l,\ell'_l)=(VV')^{1/2}\prod_le^{-|\log\ell_l-\log\ell'_l|/2}.
\]
Drop the factor $l=d$ and write $e^{-|s|/2}=\int e^{i\theta s}\varrho(\theta)\,d\theta$ with the density $\varrho(\theta)=1/(2\pi(\frac14+\theta^2))$. By independence
\[
  \iint Q_{K,p}^2\le\int_{\mathbb R^{d-1}}\prod_{l<d}\varrho(\theta_l)\,\bigl\|\mathbb E[V^{-1/2}\ell^{i\theta}]\bigr\|^2d\theta .
\]
By Lemma~\ref{lem:frequency} the part $|\theta|\le1$ is at most $CK\int e^{-2c|\theta|^2\log K}d\theta\le CK(\log K)^{-(d-1)/2}$, and the rest is at most $CK^{1-2c}$.
\end{proof}

\section{The sample}\label{sec:sample}

For a fixed partition $P$ let $\hat f_P$ be the tree estimator and $S_Pf=\mathbb E\hat f_P$, the mean over the data. We use $P$ for the projection too. Let $S_{K,p}=\mathbb E_P[S_P]$ and $s_K=\min(K/n,1)$. On an accepted leaf with $m$ points the coefficient vector is $G^{-1}m^{-1}\sum\varphi(y(X_j))Y_j$ with $\|G^{-1}\|\le2$. So $\hat f_P=\sum_jW_jY_j$ with weights that depend only on the design and the partition, $|W_j|\le C/m$ for the points of the leaf, and $S_Pf$ is linear in $f$ with $|S_Pf|\le C\sup|f|$. An accepted fit reproduces the local model. The operators $S_{K,p}$ and $F_{K,p}$ have kernels. The first is $n\,\mathbb E[W_1(x)\mid X_1=z]$, at most $Cn$ in modulus. The second need not be bounded, but $|F_{K,p}(x,z)|\le CQ_{K,p}(x,z)$ and $\int_EQ_{K,p}(x,z)\,dz=1$.

\begin{lemma}[Mean]\label{lem:mean}
Let $f$ be bounded and measurable, and $\|f\|_\infty=\sup_E|f|$.
\textup{(a)}~On a leaf $\mathcal C$ of volume $v$, $\sup_{\mathcal C}|(S_P-P)f|\le C\bigl(e^{-cnv}\|f\|_\infty+\sup_{\mathcal C}|f-P_{\mathcal C}f|/(1+nv)\bigr)$.
\textup{(b)}~$\mathbb E(1+nV)^{-1}\le s_K$ and $\mathbb Ee^{-cnV}\le Cs_K^2$.
\textup{(c)}~$\mathbb E\|(S_P-P)f\|^2\le Cs_K^2\log(e/s_K)$ if $\|f\|_\infty\le1$.
\textup{(d)}~$|\iint\Theta(S_{K,p}-F_{K,p})|\le C\sup|\Theta|\,s_K$ for bounded measurable kernels $\Theta(x,z)$.
\end{lemma}
\begin{proof}
(a) Given the number $m\ge1$ of points in $\mathcal C$, they are independent and uniform there. Let $\mathsf A$ be the event of acceptance, $r=f-P_{\mathcal C}f$, $\beta_0$ the coefficients of $P_{\mathcal C}f$ and $u=m^{-1}\sum\varphi(y(X_j))r(X_j)$, so $\mathbb Eu=0$. The mean of the fitted coefficients minus $\beta_0$ is
\[
  -\Pr(\mathsf A^c)\beta_0-\mathbb E[\mathbf 1_{\mathsf A^c}u]+\mathbb E[\mathbf 1_{\mathsf A}G^{-1}(I-G)u].
\]
By Hoeffding $\Pr(\mathsf A^c)\le Ce^{-cm}$, and $\mathbb E\|G-I\|^2\le C/m$, $\mathbb E|u|^2\le C\sup_{\mathcal C}|r|^2/m$. So the modulus is at most $C(e^{-cm}\|f\|_\infty+\sup_{\mathcal C}|r|/m)$. Average over $m\sim\mathrm{Bin}(n,v)$ with $\mathbb Ee^{-cm}\le e^{-c'nv}$ and $\mathbb E(1+m)^{-1}\le2/(1+nv)$.

(b) The first bound is $\mathbb EV^{-1}=K$. For $2\le K\le n$ use the density bound of Lemma~\ref{lem:tagged}, $\int_0^\infty e^{-cnv}K^2v\,dv=(K/(cn))^2$. The other cases are trivial.

(c) By (a) it suffices to bound $\mathbb E(1+nV)^{-2}$ for $2\le K\le n$. The part $V\le1/K$ is at most $\int_0^{1/K}K^2v(1+nv)^{-2}dv\le(K/n)^2\log(1+n/K)$, and on the rest the integrand is at most $(K/n)^2$.

(d) Apply (a) for each $x$ to $f=\Theta(x,\cdot)$, which gives $C\sup|\Theta|/(1+nV(x))$, and use (b).
\end{proof}

\begin{lemma}[Variance]\label{lem:variance}
Let $f$ be measurable with $\|f\|_\infty\le1$.
\textup{(a)}~The variance over the data of $\mathbb E[\hat f_P(x)\mid\text{data}]$, for random $P$ with $K$ leaves and law $p$, integrated over $E$, is at most $Cn^{-1}\iint Q_{K,p}^2$.
\textup{(b)}~For a fixed partition with $K$ leaves $\int\mathrm{Var}\,\hat f_P(x)\,dx\le CK/n$.
Both also hold for the noise part, that is, for $f=0$.
\end{lemma}
\begin{proof}
By the Efron--Stein inequality the variance of a statistic $G(x)$ is at most $C\sum_j\mathbb E|G-G_{-j}|^2$, where $G_{-j}$ omits the point $j$. Fix $P$, $x$ and $X_j=z$. If $z\notin \mathcal C(x)$, nothing changes. Otherwise let $l$ be the number of other points in $\mathcal C=\mathcal C(x)$. If both fits are accepted, the coefficients change by $M^{-1}u(Y_j-u^T\beta)$, where $u=\varphi(y(z))$, $M$ is the sum of $\varphi\varphi^T$ over the $l+1$ points, $\|M^{-1}\|\le2/(l+1)$, and $\beta$ is the old coefficient vector. Only one is accepted with probability at most $Ce^{-cl}$. So the change has second moment at most $C/(1+l)^2$. Averaging over $l\sim\mathrm{Bin}(n-1,|\mathcal C|)$, its $L^2$ norm is at most $C/(n|\mathcal C|)$. For the average over $P$ the norm is at most $CQ_{K,p}(x,z)/n$ by the triangle inequality. Square, integrate and sum over $j$. For one partition $\iint\mathbf 1\{z\in \mathcal C(x)\}|\mathcal C(x)|^{-2}=K$.
\end{proof}

\section{Upper bound}\label{sec:upper}

For $0<\beta<1$ let $\Phi_\beta$ be as in Section~\ref{sec:main}, $Q_\beta=(nL)^{\beta/(1+2\beta)}$, and let $\mathcal V_\beta(q)$ be the three-case expression in Theorem~\ref{thm:main}(2) with $\beta$ and $Q_\beta$ for $g$ and $Q$.

\begin{lemma}\label{lem:profile}
For large $n$ and all $q$, $\mathcal V_\beta(q)$ is nonincreasing in $q$, $\Phi_\beta(K)\ge\mathcal V_\beta(q)$ for real $K>0$, and some integer $K_\beta(q)\in[n^{1/3},2n^{1/(1+\beta)}]$ has $\Phi_\beta(K_\beta(q))\le8\mathcal V_\beta(q)$. So $\min_{K\le n}\Phi_\beta(K)\asymp\mathcal V_\beta(q)$.
\end{lemma}
\begin{proof}
Let $K_1=n^{1/(1+\beta)}$, $K_2=(nL/q)^{1/(1+\beta)}$ and $K_3=(nL)^{1/(1+2\beta)}$ in the three ranges of $q$. At these points two terms of $\Phi_\beta$ are equal to $\mathcal V_\beta(q)$, namely $K^{-\beta}/q$ and $K/(nq)$, then $K^{-\beta}/q$ and $K/(nL)$, then $K^{-2\beta}$ and $K/(nL)$. One of them decreases in $K$ and the other increases, which gives the lower bound. The two other terms are at most $\mathcal V_\beta(q)$ there, by the definition of the ranges. Rounding $K$ up at most doubles each term.
\end{proof}

\begin{proposition}\label{prop:upper}
For large $n$ and all $q$, the forest with equal weights, $K=K_g(q)$ leaves and law $p^*$ has $\sup_{f\in\mathcal F_{2R}}\mathbb E\|\hat f-f\|^2\le C\mathcal V_g(q)$.
\end{proposition}
\begin{proof}
Let $q=\infty$ first. Squared bias and variance with Lemmas~\ref{lem:bias}(a), \ref{lem:mean}(c), \ref{lem:variance}(a) and~\ref{lem:overlap} give the bound $C(K^{-2g}+s_K^2\log(e/s_K)+K/(n(1+\log K)^\kappa))$. Here $K\ge n^{1/3}$ and $K\le2n^{1/(1+g)}$, so the sum is at most $C(K^{-2g}+K/(nL))$. The risk of one tree is at most $C(K^{-g}+K/n)$ by Lemmas~\ref{lem:test}(b), \ref{lem:mean}(c) and~\ref{lem:variance}(b). For finite $q$ the trees are independent given the data, so the risk is that for $q=\infty$ plus $1/q$ times the mean conditional variance of one tree. The sum is at most $C\Phi_g(K)$.
\end{proof}

\section{Lower bound}\label{sec:lower}

An ensemble defines a probability measure $\mu$ on pairs $(K,p)$, with mass $a_j$ at $(K_j,p_j)$ for finite $q$. Let $h$ be the function of Lemma~\ref{lem:test}(c), and let $A$ be the larger of the risks at $f=1$ and $f=h$. With $S_\mu=\int S_{K,p}\,d\mu$ we have $\mathbb E\hat f=S_\mu f$, so
\begin{equation}\label{eq:mean}
  \|(I-S_\mu)f\|_D\le A^{1/2}\qquad\text{for }f\in\{1,h\}.
\end{equation}

\begin{lemma}[Empty leaves]\label{lem:empty}
There are $K_0,c>0$ with $\mathbb E[\mathbf 1\{X\in D\}(1-V)^n]\ge cs_K^2$ for all $K\ge K_0$, all $p$ and all large $n$.
\end{lemma}
\begin{proof}
If $K\ge n$, then $V\le C/K$ with probability at least $1-|B|/2$ by Markov, so the left side is at least $c$. Let $K_0\le K\le n$, and choose $i$ with $p_i\ge1/d$. With probability at least some $c_1>0$ the event $\mathsf G$ of the proof of Lemma~\ref{lem:sides}(b), for the original law, occurs and the first two splits cut the tagged cell along axis $i$. For $K/2\le k\le K-1$ let $V_k$ be the tagged volume before split $k$. By Lemma~\ref{lem:tagged} and Markov $c_2/K\le V_k\le C_2/K$ except with probability $c_1/2$. Let $E_k$ be the event that all this holds, that split $k$ cuts the tagged cell along $i$ and retains a fraction at most $c_2/(2nV_k)$, and that no later split cuts it. Given the past the cut has probability $V_kp_i(c_2/(2nV_k))^2\ge cK/n^2$. Afterwards the volume is at most $c_2/(2n)$, so the later splits miss with probability at least $c$. On $E_k$ we have $(1-V)^n\ge c$, and $X\in B$ has conditional probability at least $\rho^d$. The events $E_k$ are disjoint. Summing over $k$ gives $cK^2/n^2$.
\end{proof}

\begin{lemma}[Two constraints]\label{lem:constraints}
For large $n$ and every ensemble, $\int s_K^2\,d\mu\le C(A^{1/2}+n^{-2})$ and $\int K^{-b(p)}\,d\mu\le C(A^{1/2}+n^{-2})$.
\end{lemma}
\begin{proof}
At $f=1$ a leaf has mean prediction equal to its probability of acceptance. So $1-S_{K,p}1(x)\ge\mathbb E(1-V(x))^n$. Integrate over $D$ and $\mu$, and use \eqref{eq:mean} and Lemma~\ref{lem:empty}. For $K<K_0$, $s_K^2\le K_0^2/n^2$.

For $K\le n$, Lemmas~\ref{lem:mean}(a),(b), \ref{lem:test}(a), \ref{lem:excluded} and~\ref{lem:sides}(a) with $a=b/2$ give
\[
  |\langle h,(S_{K,p}-F_{K,p})h\rangle|\le Cs_K^2+\frac Cn\sum_{\nu\in\mathcal N}\mathbb E\Bigl[\frac{\ell^\nu}V\Bigr]\le Cs_K^2+Cs_KK^{-b/2}.
\]
With Lemma~\ref{lem:test}(c), $\langle h,(I-S_{K,p})h\rangle\ge cK^{-b}-Cs_K^2$, which is trivial for $K>n$. Integrate over $\mu$. As $h$ is supported in $D$, the left side is at most $\|h\|A^{1/2}$. Use the first bound.
\end{proof}

Now let $\beta\in(0,g]$, let $\omega$ be an axis law with positive entries, and let $\mathcal P$ be a set of axis laws with $b(p)\le\beta$ and $p_i\ge(b(p)/\beta)\,\omega_i$ for all $i$ and $p\in\mathcal P$. By \eqref{eq:compare} we may take all laws with $\beta=g$, $\omega=p^*$, or one law $p$ with positive entries with $\beta=b(p)$, $\omega=p$. Constants may now depend on $\beta$ and $\omega$.

\begin{proposition}\label{prop:lower}
For large $n$, all $q$ and every ensemble with laws in $\mathcal P$, $A\ge c\mathcal V_\beta(q)$.
\end{proposition}

The proof takes the rest of this section. If $A>n^{-\beta/(1+\beta)}=\mathcal V_\beta(1)$, we are done. Otherwise Lemma~\ref{lem:constraints} gives
\begin{equation}\label{eq:small}
  \int s_K^2\,d\mu+\int K^{-b}\,d\mu\le Cn^{-a^*},\qquad a^*=\frac\beta{2(1+\beta)}.
\end{equation}
Let $m=m(K,p)=K^{b(p)/\beta}\in[1,K]$, so $m^{-\beta}=K^{-b}$. Put $\sigma=1/(4(1+\beta))$ and let $c_0\in(0,1]$ be small. Call $(K,p)$ \emph{admissible} if $m\ge n^\sigma$ and $K\le c_0n$. By \eqref{eq:small} the other pairs have $\mu$-mass $o(1)$. Let $M$ be a median of $m$ under $\mu$. For large $n$ the admissible pairs with $m\le M$ have mass at least $\frac14$, and so have those with $m\ge M$. So $n^\sigma\le M\le c_0n$. By Lemma~\ref{lem:constraints} $\frac12M^{-\beta}\le C(A^{1/2}+n^{-2})$, hence
\begin{equation}\label{eq:squared}
  A\ge cM^{-2\beta}.
\end{equation}
Admissible laws have $b\ge\sigma\beta$, so $p_i\ge\pi_i(\sigma\beta)$, and they lie in a fixed compact set of laws with positive entries.

\begin{lemma}[Typical leaves]\label{lem:typical}
For $\epsilon_0>0$ there is $C$ such that for all $K\ge2$ and $p$, with probability at least $1-\epsilon_0$, $|\log_2V+\log_2K|\le C$ and $|\log_2\ell_i+p_i\log_2K|\le C(\log(eK))^{1/2}$ for all $i$.
\end{lemma}
\begin{proof}
The first bound is Markov for $V$ and $V^{-1}$. Given the times and the fractions of the cuts, the axes are independent. So $-\log_2\ell_i$ has conditional mean $-p_i\log_2V$ and variance at most the sum of the $(\log_2Z)^2$. Its expectation is at most $C\sum_{k<K}2/(k+1)$. Use Chebyshev.
\end{proof}

\begin{lemma}[Noise]\label{lem:noise}
$A\ge cM/(nL)$.
\end{lemma}
\begin{proof}
\emph{Test kernel.} Let $H=\lfloor\log_2M\rfloor$, $t_i=\omega_i\log_2M$, and let $\mathcal W$ be the set of $v\in\{0,1,\dots\}^d$ with $\sum v_i=H$ and $|v_i-t_i|\le C_1(\log n)^{1/2}$. So $|\mathcal W|\le CL$. For $v\in\mathcal W$ let $\Theta_v=\sum_S\mathbf 1_S\otimes\mathbf 1_S/|S|$ over the dyadic boxes $S\subset D$ with sides $2^{-v_i}$. This is an orthogonal projection. Put $\Theta=\sum_{v\in\mathcal W}\Theta_v$. Then $\sup\Theta\le CML$. As the one-dimensional dyadic projections are nested, $\iint\Theta_v\Theta_{v'}\le\prod_i2^{\min(v_i,v'_i)}=2^H\prod_i2^{-|v_i-v'_i|/2}$, so $\iint\Theta^2\le CML$.

\emph{A grid for each leaf.} Let $(K,p)$ be admissible with $m\ge M$. Then $K\ge M$ and $p_i\log K\ge\omega_i\log m\ge\omega_i\log M$. Use Lemma~\ref{lem:typical} with $\epsilon_0=|B|/2$. With probability at least $|B|/2$ we have $X\in B$, and $a_i=-\log_2\ell_i$ satisfies $a_i\ge t_i-C(\log n)^{1/2}$ and $\sum a_i\ge H-C$. Then some $v\in\mathcal W$ has $v_i\le a_i+C$ for all $i$, if $C_1$ is large. To find it, round the $t_i$ to integers with sum $H$, cap the $i$-th at $\lfloor a_i\rfloor$ plus a constant, and put the removed units, at most $C(\log n)^{1/2}$, where the caps allow. So the leaf $\mathcal C'$ of $X$ meets at most a constant number $N_*$ of boxes of this grid. For large $n$ they all lie in $D$, because the sides of the leaf and of the grid tend to $0$ uniformly and $B$ has positive distance from the boundary of $D$.

\emph{Comparison.} The kernel of $F_{K,p}$ is the mean of $\sum\psi\otimes\psi$ over the leaves and an orthonormal basis $(\psi)$ of each local model. So $\iint\Theta F_{K,p}=\mathbb E\sum\langle\psi,\Theta\psi\rangle\ge0$ for all $(K,p)$. If $(K,p)$ is admissible with $m\ge M$, keep for each leaf $\mathcal C'$ as above only $\psi=\mathbf 1_{\mathcal C'}/|\mathcal C'|^{1/2}$ and its grid, which contribute $\sum_S|\mathcal C'\cap S|^2/(|\mathcal C'||S|)\ge2^H|\mathcal C'|/N_*$ by Cauchy--Schwarz. These leaves have mean total volume at least $|B|/2$, so $\iint\Theta F_{K,p}\ge cM$. Hence $\iint\Theta F_\mu\ge cM$ for $F_\mu=\int F_{K,p}\,d\mu$. By Lemma~\ref{lem:mean}(d) and \eqref{eq:small}
\[
  \Bigl|\iint\Theta(S_\mu-F_\mu)\Bigr|\le CML\int s_K\,d\mu\le CMLn^{-a^*/2},
\]
so $\iint\Theta S_\mu\ge cM$ for large $n$.

\emph{Noise.} Write $\hat f=\sum_jW_jY_j$ with the weights of the forest. Given design and partitions the noise is centred, so $A\ge\int_D\sum_j\mathbb EW_j(x)^2dx$. By symmetry and Jensen $\sum_j\mathbb EW_j(x)^2\ge n\int(\mathbb E[W_1(x)\mid X_1=z])^2dz=n^{-1}\int S_\mu(x,z)^2dz$. As $\Theta$ is supported in $D\times D$,
\[
  A\ge\frac1n\int_D\!\int_ES_\mu^2\ge\frac{(\iint\Theta S_\mu)^2}{n\iint\Theta^2}\ge\frac{cM}{nL}.\qedhere
\]
\end{proof}

\begin{lemma}[One tree fluctuates]\label{lem:onetree}
If $c_0$ is small, then for large $n$ and admissible $(K,p)$, at $f=h$,
\[
  \mathbb E\bigl\|\hat f_P-\mathbb E[\hat f_P\mid\textup{data}]\bigr\|_D^2\ge c\Bigl(K^{-b}+\frac Kn\Bigr).
\]
\end{lemma}
\begin{proof}
Given design and partitions the noise is centred, so the variances over $P$ of the signal part $\sum W_jh(X_j)$ and of the noise part $\sum W_j\xi_j$ add up in the mean.

\emph{Noise.} With probability at least $|B|/2$ we have $X\in B$ and $c/K\le V\le C/K$. Then for small $c_0$ the leaf is accepted and has at most $2nV$ points with probability at least $\frac12$. The weights sum to one over these points, so $\sum W_j^2\ge cK/n$. So the noise part has second moment at least $cK/n$, while its mean over $P$ has at most $CK/(n(1+\log K)^\kappa)=o(K/n)$ by Lemmas~\ref{lem:variance}(a) and~\ref{lem:overlap}.

\emph{Signal.} We may assume $K/n\le K^{-b}$. By Jensen over the design the variance of the signal part is at least $\mathbb E\|S_Ph-h\|_D^2-\|S_{K,p}h-h\|_D^2$. By Lemma~\ref{lem:mean}(c) $\mathbb E\|(S_P-P)h\|^2\le CK^{-2b}\log(en)=o(K^{-b})$, since $K^{-b}=m^{-\beta}\le n^{-\sigma\beta}$. So by Lemma~\ref{lem:test}(c) the first term is at least $cK^{-b}$, and by Lemma~\ref{lem:bias}(c) the second is $o(K^{-b})$.
\end{proof}

\begin{proof}[End of the proof of Proposition~\ref{prop:lower}]
For $q=\infty$, \eqref{eq:squared} and Lemma~\ref{lem:noise} give $A\ge c\Phi_\beta(M)$. For finite $q$ the trees are independent given the data, so the risk at $h$ is at least $\sum_ja_j^2\,\mathbb E\|\hat f_j-\mathbb E[\hat f_j\mid\text{data}]\|_D^2$. By Lemma~\ref{lem:onetree} this is at least $c\sum a_j^2(m_j^{-\beta}+K_j/n)$ over the admissible $j$. Those with $m_j\le M$ have total weight at least $\frac14$, so $\sum a_j^2\ge1/(16q)$ over them, and $m_j^{-\beta}\ge M^{-\beta}$. The same holds for those with $m_j\ge M$, where $K_j\ge m_j\ge M$. So $A\ge c(M^{-\beta}/q+M/(nq))$. Altogether $A\ge c\Phi_\beta(M)\ge c\mathcal V_\beta(q)$ by Lemma~\ref{lem:profile}.
\end{proof}

\section{Proofs of the main results}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(2)},\textup{(3)} and Proposition~\ref{prop:two}]
Part (2) and the attainment in (3) follow from Propositions~\ref{prop:upper} and~\ref{prop:lower} and Lemma~\ref{lem:profile}. Proposition~\ref{prop:lower} for all laws and for one law also gives Proposition~\ref{prop:two}.

\emph{Number of trees.} Let $\varrho_n(q)=\mathcal V_g(q)/\mathcal V_g(\infty)$. By (2), $\mathrm{Risk}_n(q)/\mathrm{Risk}_n(\infty)\asymp\varrho_n(q)$ uniformly in $q$. Here $\varrho_n=1$ for $q\ge Q$, $\varrho_n(q)=(Q/q)^{1/(1+g)}$ for $L\le q\le Q$, and $\varrho_n(q)\ge(Q/L)^{1/(1+g)}\to\infty$ for $q\le L$. So $\varrho_n(q_n)$ is bounded for large $n$ if and only if $q_n\ge cQ$ for some $c>0$ and all large $n$.

\emph{One fixed law $p\ne p^*$.} If some $p_i=0$, then $b(p)=0$, and Lemma~\ref{lem:constraints} gives $A\ge c$, while $\mathrm{Risk}_n(q)\le C\mathcal V_g(1)\to0$. Otherwise $b=b(p)<g$, and the infimum is at least $c\mathcal V_b(q)$. Let $k=K_b(q)\ge n^{1/3}$, $\lambda\in(b/g,1)$, $k'=\lceil k^\lambda\rceil$ and $\tau=\min(\lambda g-b,1-\lambda)>0$. Comparing the four terms, $\mathcal V_g(q)\le\Phi_g(k')\le2k^{-\tau}\Phi_b(k)\le16k^{-\tau}\mathcal V_b(q)$. So the ratio is at least $cn^{\tau/3}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(5)} and Proposition~\ref{prop:fits}]
For $\Lambda=\{0\}$ all $r_i=1$ and $\pi_i(t)=t(4-t)/4$. So $p^*$ is uniform and $g^2-4g+4/d=0$, which gives $g=2-2\sqrt{1-1/d}$ and $dg=2/(1+\sqrt{1-1/d})<2$. This is equivalent to $2g/(1+2g)<4/(d+4)$. By Lemma~\ref{lem:profile}, $\min_{K\le n}\Phi_g(K)\ge\mathcal V_g(\infty)=(nL)^{-2g/(1+2g)}$ for all $q$. As $L$ is a power of $\log n$, this is at least $n^{-4/(d+4)+\tau}$ for some $\tau>0$ and large $n$. With Proposition~\ref{prop:two}(a) this gives Proposition~\ref{prop:fits}, and with (2) the bound for the risk. The order $K^{-2g}$ is (4) for $b(p^*)=g$, and $2g<4/d$. For $d=2$ insert $g=2-\sqrt2$ and $L=\sqrt{\log n}$ in (2).
\end{proof}

\paragraph{The limits in Table~\ref{tab:bias}.}
Let $d=2$, $\Lambda=\{0\}$, $p$ uniform and $f(x)=x_1$, and put $g=2-\sqrt2$ and $g'=2+\sqrt2=4-g$. The error of one tree is $\frac1{12}\mathbb E\ell_1^2$. By \eqref{eq:moment} with $u=2e_1$ and $a=0$, $M_s(k)=\mathbb E[\ell_1^2V^s]$ satisfies
\[
  M_s(k+1)=M_s(k)-\frac{(s+g)(s+g')}{(s+2)(s+4)}\,M_{s+1}(k),\quad M_s(1)=1.
\]
The products of these fractions over $s=0,\dots,k-1$ are the moments $\mathbb E(AB)^k$ of independent Beta variables $A$ and $B$ with parameters $(g,2-g)$ and $(g',4-g')$. So $\mathbb E\ell_1^2=\mathbb E(1-AB)^{K-1}$. Given $B$, substitute $t=KA$ in the integral over $A$. By dominated convergence, with a constant times $B^{-g}$ as the bound,
\[
  K^g\,\mathbb E\ell_1^2\to\lambda:=\frac{\mathbb EB^{-g}}{\Gamma(2-g)}=\frac{6\,\Gamma(2\sqrt2)}{\Gamma(2+\sqrt2)^2\,\Gamma(\sqrt2)} .
\]
The limit for one tree is $\lambda/12$. For the forest, \eqref{eq:limit} gives $\|c_1\partial_1w_1\|^2$, since $\partial_2f=0$. In the proof of Lemma~\ref{lem:limit} we have $d_1=\lambda/\int_Ew_1$ and $\sigma_1^2=1/12$, so $c_1=\lambda/(12\int_Ew_1)$. The remaining integrals are Beta integrals.

\begin{proof}[Proof of Proposition~\ref{prop:explicit}]
We have $dg=2/(1+\sqrt{1-1/d})\le2/(1+\sqrt{1/2})<9/5$, so $2g/(1+2g)<18/(18+5d)$. By Proposition~\ref{prop:lower} the bound holds for large $n$, as $\mathcal V_g(q)\ge(nL)^{-2g/(1+2g)}$. Also $4/(d+4)-18/(18+5d)=2d/((d+4)(18+5d))>0$.

It remains to bound $A$ below by a positive constant for each fixed $n$, uniformly in $q$ and the ensemble. For $\Lambda=\{0\}$ we have $S_Pf=(1-(1-|\mathcal C|)^n)P_{\mathcal C}f$ on a leaf $\mathcal C$. So
\[
  \langle h,(I-S_P)h\rangle=\|(I-P)h\|^2+\sum_{\mathcal C}(1-|\mathcal C|)^n\|P_{\mathcal C}h\|_{L^2(\mathcal C)}^2
\]
is nonnegative, and by Lemma~\ref{lem:test}(c) and \eqref{eq:mean} $\|h\|A^{1/2}\ge c\int K^{-b(p)}d\mu\ge c\int K^{-1}d\mu$. By Lemma~\ref{lem:tagged} there is $K_0$ with $\Pr(X\in B,\,V\le\frac12)\ge|B|/2$ for $K\ge K_0$ and all $p$. So $\int_D(1-S_{K,p}1)\,dx\ge2^{-n}|B|/2$ for these $K$, and it is nonnegative for all $K$. Either $\mu(K<K_0)\ge\frac12$, and the first bound gives $A\ge c$, or $\mu(K\ge K_0)\ge\frac12$, and \eqref{eq:mean} with $f=1$ gives $A\ge c\,4^{-n}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:bench}]
Let $\Lambda_1=\{0,e_1,\dots,e_d\}$, whose local model consists of the affine functions. Cut $E$ into $K=m^d$ equal cubes, $m=\lceil n^{1/(d+4)}\rceil$, and let $\tilde f$ be the tree estimator for this fixed partition $P$ and $\Lambda_1$. Lemmas~\ref{lem:mean}(a) and~\ref{lem:variance}(b) hold for every fixed partition. For $f\in\mathcal F_2$ Taylor's formula at the centre of a cube gives $\sup|(I-P)f|\le Cm^{-2}\le Cn^{-2/(d+4)}$. The cubes have volume $v$ with $nv\ge cn^{4/(d+4)}$, so by Lemma~\ref{lem:mean}(a) $\sup|(S_P-P)f|\le Cn^{-2/(d+4)}$. The integrated variance is at most $CK/n\le Cn^{-4/(d+4)}$.
\end{proof}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Optimal\penalty1000{}Risk\penalty1000{}Volume\penalty1000{}Split\penalty1000{}Random\penalty1000{}Forests} ($1000$ declarations axiom-checked in the sealed snapshot, plus $25$ generated lemmas; $996$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $1$ of $1$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked claims:} $6$ of $31$ ($19\%$) proved in pure-kernel Lean~4; $25$ written, left out of the Lean counts.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 6/6 exact (automated check only). Witnesses (OptimalRiskVolumeSplitRandomForests/axioms.out): 6 of 6 selected binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures (selected for this paper: $28$ definitions, $6$ theorem signatures), $6$ of $6$ selected binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/volume-split-forests-miss-the-c2-minimax-rate}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main}: Optimal risk & Lean Kernel & \texttt{Optimal\penalty1000{}Risk\penalty1000{}Volume\penalty1000{}Split\penalty1000{}Random\penalty1000{}Forests.\allowbreak{}volume\_\allowbreak{}forest\_\allowbreak{}minimax} \\
Proposition~\ref{prop:two}: Two functions & Lean Kernel & \texttt{Optimal\penalty1000{}Risk\penalty1000{}Volume\penalty1000{}Split\penalty1000{}Random\penalty1000{}Forests.\allowbreak{}forest\_\allowbreak{}profile\_\allowbreak{}lower} \\
Proposition~\ref{prop:fits}: Constant fits & Lean Kernel & \texttt{Optimal\penalty1000{}Risk\penalty1000{}Volume\penalty1000{}Split\penalty1000{}Random\penalty1000{}Forests.\allowbreak{}constant\_\allowbreak{}two\_\allowbreak{}tests} \\
Proposition~\ref{prop:explicit}: A bound for every sample size & Lean Kernel & \texttt{Optimal\penalty1000{}Risk\penalty1000{}Volume\penalty1000{}Split\penalty1000{}Random\penalty1000{}Forests.\allowbreak{}constant\_\allowbreak{}obstruction} \\
Proposition~\ref{prop:bench}: Another estimator & Lean Kernel & \texttt{Optimal\penalty1000{}Risk\penalty1000{}Volume\penalty1000{}Split\penalty1000{}Random\penalty1000{}Forests.\allowbreak{}benchmark\_\allowbreak{}estimator} \\
Lemma~\ref{lem:affine}: Rescaling & Lean Kernel & \texttt{Optimal\penalty1000{}Risk\penalty1000{}Volume\penalty1000{}Split\penalty1000{}Random\penalty1000{}Forests.\allowbreak{}affine\_\allowbreak{}rescaling} \\
Lemma~\ref{lem:tagged}: Tagged cell & Written & Written proof. Lean proves the transition (tagged\_transition), the moments (volume\_moment) and the density (tagged\_volume\_law) outside the compared statements. \\
Lemma~\ref{lem:sides}: Powers of the sides & Written & Written proof. Lean has the bounds for the excluded indices (excluded\_side\_estimates, critical\_side\_lower) outside the compared statements. \\
Lemma~\ref{lem:excluded}: Excluded indices & Written & Written proof. \\
Lemma~\ref{lem:test}: Test function & Written & Written proof. Lean has these bounds (leaf\_upper, approximation\_upper, pairing\_lower) outside the compared statements. \\
Lemma~\ref{lem:split}: Split operators & Written & Written proof. The Lean proof of the bias uses real powers and a recursion at the first split instead. \\
Lemma~\ref{lem:powers}: Powers & Written & Written proof. The Lean proof of the bias uses real powers and a recursion at the first split instead. \\
Lemma~\ref{lem:eigen}: First eigenline & Written & Written proof. The Lean proof of the bias uses real powers and a recursion at the first split instead. \\
Lemma~\ref{lem:resolvent}: Resolvent & Written & Written proof. The Lean proof of the bias uses real powers and a recursion at the first split instead. \\
Lemma~\ref{lem:power}: Differences in the number of splits & Written & Written proof. The Lean proof of the bias uses a recursion at the first split instead. \\
Lemma~\ref{lem:mellin}: Transform & Written & Written proof. The Lean proof of the bias uses a recursion at the first split instead. \\
Lemma~\ref{lem:asym}: Asymptotics & Written & Written proof. The Lean proof of the bias uses a recursion at the first split instead. \\
Lemma~\ref{lem:bias}: Bias of the infinite forest & Written & Written proof. Parts (a) and (b) are also in part (4) of the main theorem. \\
Lemma~\ref{lem:limit}: The limit & Written & Written proof. The statement is also in part (4) of the main theorem. \\
Lemma~\ref{lem:frequency}: Joint frequencies & Written & Written proof. The Lean proof counts cuts along each axis with multinomial probabilities instead. \\
Lemma~\ref{lem:overlap}: Overlap & Written & Written proof. Lean proves the bound for each fixed axis law with positive entries (overlap) by counting cuts, outside the compared statements. \\
Lemma~\ref{lem:mean}: Mean & Written & Written proof. \\
Lemma~\ref{lem:variance}: Variance & Written & Written proof. Lean has no such variance bound. For functions in the smoothness class it bounds the loss instead (infinite\_loss, tree\_upper), outside the compared statements. \\
Lemma~\ref{lem:profile}: Minimum of the four terms & Written & Written proof. The comparison of the two orders for beta = g is also in part (2) of the main theorem. \\
Proposition~\ref{prop:upper}: Upper bound & Written & Written proof. The statement with some K <= n is also in part (2) of the Lean main theorem. \\
Lemma~\ref{lem:empty}: Empty leaves & Written & Written proof. Lean proves such a bound for K >= 4 and n >= 1 (interior\_empty) outside the compared statements. \\
Lemma~\ref{lem:constraints}: Two constraints & Written & Written proof. \\
Proposition~\ref{prop:lower}: Lower bound & Written & Written proof. For all laws the Lean theorem forest\_profile\_lower has this bound. For one law with positive entries it bounds only the worst risk over the smoothness class, not the larger risk at the two functions. \\
Lemma~\ref{lem:typical}: Typical leaves & Written & Written proof. \\
Lemma~\ref{lem:noise}: Noise & Written & Written proof with dyadic grids. The Lean proof averages boxes around the query point over dilations instead. \\*
Lemma~\ref{lem:onetree}: One tree fluctuates & Written & Written proof. \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\needspace{5\baselineskip}
\section{Reproducibility and use of AI}\label{sec:replay}

The script \texttt{compute.py} computes Tables~\ref{tab:exp} and~\ref{tab:bias}. For Table~\ref{tab:bias} it iterates the operator of one split on polynomials with rational coefficients. It evaluates the limits from the formulas in Section~\ref{sec:proofs} in floating-point numbers. It checks that the integral of $x_1(f-F_Kf)$ agrees exactly with the error of one tree, as it must because $I-P$ is a projection. No proof uses these computations. The script needs only the Python standard library and a helper module that records checks and values. \texttt{plot.py} draws the graphical abstract of the illustrated edition. This \mbox{paper's} public repository holds the Lean~4 library, \texttt{axioms.out}, \texttt{fidelity.json} and \texttt{receipt.json}, and its folder \texttt{paper/} contains the two scripts, the helper module and the recorded values \texttt{numbers.json}.

The Lean statements compared with this paper are Theorem~\ref{thm:main}, Propositions~\ref{prop:two}--\ref{prop:bench} and Lemma~\ref{lem:affine}. The file \texttt{fidelity.json} marks the claims C1 to C5 as main. They are the parts (1) to (5) of Theorem~\ref{thm:main}, which the Formal Verification Summary counts as one main result. The library contains no \texttt{sorry} and no \texttt{native\_\allowbreak{}decide}, assumes no external theorem, and uses only the standard axioms \texttt{propext}, \texttt{Classical.\allowbreak{}choice} and \texttt{Quot.sound}. It defines the partition by the triples $(W_k,I_k,S_k)$ of Section~\ref{sec:conv}. That every realization of the rule gives the same law is argued only in this paper.

The Lean proofs reach the same statements by partly different routes. For the bias they use a recursion at the first split with real powers of the sides, in place of the Mellin transform and the resolvent of Sections~\ref{sec:operators} and~\ref{sec:transform}. The overlap in Lemma~\ref{lem:overlap} is bounded, for one fixed axis law, by counting cuts along each axis with multinomial probabilities. In Lemma~\ref{lem:noise} boxes around the query point, averaged over dilations, replace the dyadic grids. In place of the variance bounds of Lemma~\ref{lem:variance} Lean bounds the loss for functions in $\mathcal F_{2R}$. The lemmas of Sections~\ref{sec:tagged}--\ref{sec:lower} are not among the compared statements, and Lean proves some of them only in the weaker form that the theorems need. For Proposition~\ref{prop:lower} and one fixed law with positive entries, the Lean theorem \texttt{forest\_\allowbreak{}profile\_\allowbreak{}lower} bounds the worst risk over $\mathcal F_{2R}$ and not $A$. AI systems developed the proof, the Lean formalization and the manuscript. No human mathematician has yet refereed the proof.

\end{document}